\documentclass[11pt]{article}
\usepackage[margin=.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksdepth=1]{hyperref}
\hypersetup{pdftitle={Inverse-linear center cost for unique twelve-face optima on five parallel segments},pdfauthor={Atsuo Sadahiro}}
\newtheorem{thm}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Inverse-linear center cost for unique twelve-face optima\\ on five parallel segments}
\author{Atsuo Sadahiro}
\date{CORE P6, version 1, 1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
For five parallel segments with minimum half-length one and maximum half-length $1+t$, we study the least possible maximum center norm $F(t)$ under a positive margin and a unique twelve-face optimum. We prove $0<\liminf tF(t)\le\limsup tF(t)\le2$. The lower bound allows a vanishing margin. At the last singular axis direction, a rescaled height separates two affine score lines even when their original normalizations diverge. The upper construction is certified by exact polynomial signs. The optimal leading constant remains undetermined.
\end{abstract}
\section{Problem and results}\label{sec1}
For five parallel segments $S_i=c_i+[-h_i,h_i]u$ in $\R^3$ with unit axis $u$, set $S_{-i}=-S_i$. A face is a signed triple of distinct absolute indices modulo reversal of all signs. Its weight is the distance of the convex hull of its segments from zero. A family detects when every signed edge modulo reversal occurs evenly and the number of alternating triples in increasing absolute-index order is odd. The greatest minimum weight of a detecting family is the margin $M$ of \cite[Theorem 1]{P3}. Require $M>0$ and a unique maximizing family of size twelve, with uniqueness tested against all sizes. With minimum and maximum half-lengths $1,1+t$, write $F(t)$ for the infimal maximum center norm as in \cite[Section 12]{P5}. The origin is fixed and the three intermediate half-lengths are free in $[1,1+t]$.

\paragraph{Main result and proof route.}
Theorem~\hyperref[thm14]{14} in Section~\hyperref[sec41]{41} states the unrestricted result. Sections~\hyperref[sec2]{2}--\hyperref[sec27]{27} treat a vanishing transformed axis (Theorem~\hyperref[thm9]{9}). Sections~\hyperref[sec28]{28}--\hyperref[sec35]{35} control limits of one-norm below one (Theorem~\hyperref[thm12]{12}). Sections~\hyperref[sec36]{36}--\hyperref[sec40]{40} reduce the boundary to two carrier types across three rim cases (Theorem~\hyperref[thm13]{13}). Sections~\hyperref[sec41]{41}--\hyperref[sec44]{44} finish the lower bound and Section~\hyperref[sec45]{45} gives the construction. Section~\hyperref[sec2]{2} gives a direct proof of the disk and margin inputs from \cite{P3}. Section~\hyperref[sec46]{46} checks the singular estimates and enumeration. Section~\hyperref[sec47]{47} checks transfers between regimes.

Write $R=\max_i\norm{c_i}$. Take a sequence $t\downarrow0$ and the generic subsequence reduction in Section~\hyperref[sec2]{2}. Three centers are sent to the standard basis by $T$. Use
\[
 p_i=Tc_i,\quad d=Tu,\quad D=\norm d,\quad G=MT,\quad
 H=GG^T,\quad g_i=G^T e_i.
\]
Stars denote limits. All relabelings below allow sign changes.
\begin{thm}\label{thm1}
After extraction, $p_4^*=e_1$ and $p_5^*$ is a vertex or belongs to an open edge of the coordinate octahedron. If $d^*=0$ and $\operatorname{rank}H^*\ge2$, the indices can be chosen so that
\[
 H^*=\operatorname{diag}(\lambda,1-\lambda,0),\quad 0<\lambda<1,\qquad
 p_5^*=xe_1+(1-x)e_2,\quad 0\le x\le\lambda .
\]
\end{thm}
\begin{thm}\label{thm2}
Assume $D\to0$ and $\operatorname{rank} H^*\ge2$. For either rim size we have
\[
 |d_3|+\norm{g_3}=O(t),\qquad R=\Omega(\max\{1,M\}/t).
\]
\end{thm}
Constants may depend on the limit. No lower bound on $|d_3|/D$ is assumed.
\newpage
\section{Reduction without bounded centers}\label{sec2}
We use the upper disk construction of \cite[Section 18]{P3} and the basis argument of \cite[Appendix C]{P5}. Here we give the details needed when $R$ is unbounded. We may perturb the centers at each stage into the generic position of \cite[Section 2]{P5}. Face weights are 1-Lipschitz in maximum displacement. Taking the displacement below one third of the gap to the best different family, half the margin and $t$ preserves the support and the condition $tR\to0$. The theorems concern these generic representatives. A nonempty proper cycle in the winner either detects or can be removed. In fact all qualifying faces together have boundary nullity one, since any independent cycle gives a competitor directly or by addition. Four labels cannot simultaneously reach the margin in one direction: the four triples give an even cycle.

\paragraph{The disk.}
Project along $u$. The upper hull of the lifted signed centers $c_i-h_{|i|}u$ gives a triangulated disk detecting after reduction modulo reversal. Its faces qualify by the margin identity
\[
 \max_i\big(|v\cdot c_i|-h_i|v\cdot u|\big)\ge M\norm v .
\]
Here the disk input and identity are from \cite{P3}. If there are $2k$ rim vertices, $r$ interior vertices and $b$ doubled interior labels, the disk has $2k+2r-2$ triangles and $r\le5-k+b$. Hence $k\ge2$, $b\ge2$, $k+b\le5$.

Send a maximum absolute determinant triple to the basis by $A$. All transformed centers lie in the unit coordinate cube. The identity gives
\[
 M A\mathbb B+[-1,1]Au\ \subset\ \operatorname{conv}\{\pm Ac_i\},
\]
where $\mathbb B$ is the Euclidean unit ball. Thus $Au,MA$ are bounded. For a doubled label take any convex rim representation of its projection. Its signed center differs from the combination by $\tau u$ with $|\tau|\le t$: compare the two upper lifts with the combination and its reflection. Doubled centers therefore limit into the rim hull in this frame.

If $k=2,b=3$ the limit would have dimension at most two, impossible since it contains the basis. Thus $b=2$ and $k=2$ or 3. In both cases there are exactly twelve triangles, without cancellation. For $k=3$ use the three rim centers, and for $k=2$ use the two rim centers and the single interior label not doubled. Their limits in the $A$ frame span space by the same argument. A bounded change of basis with bounded inverse gives $T$. The limiting center hull is the octahedron $P=\{\norm{x}_1\le1\}$. No lower bound on $D$ was used.

\newpage
\paragraph{Direct justification of the disk input.}
For clarity we give the needed direction of the margin argument and the parity argument here. Use the representatives $c_{-i}=-c_i$ and lengths $h_{-i}=h_i$. For generic nonzero planar vectors $q_i$ with no two collinear put $q_{-i}=-q_i$. On a signed triple record one if the projected triangle contains zero, and zero otherwise. This is unchanged by simultaneous sign reversal. On any binary cycle its sum modulo two equals the alternating count modulo two.

Indeed deform the five directions one at a time, allowing just one pair of absolute labels to become collinear at each crossing. This can be done via intermediate directions avoiding all endpoint coincidences. A change for a triple occurs precisely at an edge whose two signed rays become opposite. The presence of the third ray on one side of this line or the other determines which side of the crossing contains zero. Thus the parity change is the multiplicity of that signed edge class, which is even. At $q_i=(1,i)$ the unique dependence on each increasing triple has sign pattern $+-+$ up to reversal, proving the assertion.

Take a unit normal $v$ and choose one point of each segment minimizing the absolute scalar product with $v$. If all five minima were below $M$, project these points to $v^\perp$. Perturb the projected vectors to generic ones and pass back to the limit. Some triple of the winning family projects over zero by parity, using a fixed triple on a subsequence and compactness of its convex weights. Its convex combination is parallel to $v$ and has norm below $M$, impossible. This proves the displayed margin inequality of Section~\hyperref[sec2]{2} by homogeneity.

In the disk construction take projected centers in generic planar position (apart from imposed antipodes). The upper hull over the projection is a graph. For an upper supporting normal $v$ with $v\cdot u>0$ its support is the maximum in the margin inequality. Thus no upper face contains both signs of one label. Generic perturbation excludes four coplanar lifted vertices of distinct absolute labels, since one such center can be moved freely, and excludes collinear projected triples of distinct labels. These are finitely many proper algebraic conditions. The resulting upper graph triangulates the projected polygon. All points of every face's signed segments lie on or above the lower bound $M\norm v$ in scalar product with its outward normal, so the face qualifies.

Each interior edge occurs twice and the rim edges pair by reversal. Exactly one projected triangle contains zero: the polygon contains it in its interior and no triangulation edge passes through zero. The parity argument survives cancellation of reversed triangles. The disk therefore gives a detecting family of qualifying faces, which must be the winner by uniqueness.
\newpage
\section{Carriers and contact}\label{sec3}
After translation the lifted points are $p_i+(1-h_{|i|})d$ and tend to the same limits as the centers. Pass to a fixed disk. Every actual triangle has its limiting centers on one face of $P$, by taking limits of unit supporting normals. A carrier is the set of vertices of the smallest face containing the limiting point. Each of labels 4 and 5 therefore has a carrier of size one, two or three.

Use increasing triples in lexicographic order, signs $+++ ,++-,+-+,+--$, numbered from zero. Keep a triple exactly when the signed union of its carriers contains no opposite vertices. Enumerate binary cycles on these columns and retain those of size twelve, odd evaluation and selected nullity one. The table gives counts before edge-degree filtering. A bar denotes a negative sign.
\begin{center}
\begin{tabular}{ccrr}
4&5&Allowed faces&Survivors\\\hline
1&1&25&438\\
1&2&28&1584\\
1&12&21&30\\
1&23&23&120\\
12&12&18&0\\
12&$1\bar2$&14&0\\
12&13&17&0\\
1&123&18&0\\
12&123&15&0\\
12&$1\bar2 3$&12&0\\
123&123&13&0\\
123&$1\bar2 3$&10&0
\end{tabular}
\end{center}
These exhaust the possibilities by signing, exchanging the extras and permuting coordinates: on a common set of indices only relative signs matter up to global reversal. The first assertion follows.

\paragraph{A vertex forces eight equalities.}
Take $p_4^*=e_1$. For every sign vector $v\in\{\pm1\}^3$,
\[
 \norm{G_*^Tv}+|v\cdot d^*|=1.
\]
Containment gives the upper bound. Strict inequality would qualify the three signed basis labels and the appropriate sign of 4 at the same normal for all large stages. When $d^*=0$, expanding the eight squares gives diagonal $H^*$ of trace one. The remaining argument assumes $d^*=0$ and rank at least two.
\newpage
\section{Which diagonal metrics survive?}\label{sec4}
For a compatible triple choose a common facet, with sign vector $v$. Its only possible intersection with $G_*\mathbb B$ is $H^*v$, by the equality of support functions and uniqueness of the supporting point of a linear image of the ball in a direction of positive support. If the triangle of limiting centers misses that point, it is disjoint from $G_*\mathbb B$. Strict separation persists for the moving hull and $G\mathbb B+[-(1+t),1+t]d$, so the face qualifies.

Let $J$ be the indices of positive diagonal entries. In absolute coordinates the contact has barycentric weights $H^*_{ii}$. For an edge carrier $ij$ of 5 with weight $x$ on $i$, membership in a triangle depends only on $J$ and, if both weights are positive, the comparison of $x$ with $H^*_{ii}/(H^*_{ii}+H^*_{jj})$. Indeed the other two points are vertices. If the edge is represented but one endpoint is absent, the remaining endpoint must supply the excess on its side. When only one of the two weights is positive its vertex must occur. These rules give 24 tests over the four surviving carrier types and four possible $J$.

Discard supports using any signed edge more than four times (at most twice on each lift). Add all forced faces and reject boundary nullity above one. The only nonempty rows are
\begin{center}
\begin{tabular}{ccclr}
4&5&$J$&Comparison&Supports\\\hline
1&2&12&none&136\\
1&12&12&$x<\lambda$&2\\
1&12&12&$x=\lambda$&6
\end{tabular}
\end{center}
This proves Theorem~\hyperref[thm1]{1}. The two strict-side supports are included among the six equality-case supports.

\paragraph{Checking lifts.}
The four-rim case must have labels 1 and 2 on the rim since doubled limits lie in the rim hull. Use cycles $(1,2,-1,-2)$ or $(1,-2a,3b,-1,2a,-3b)$ with $a,b=\pm1$. Choose one sign per triangle up to global reversal. Require the six or four boundary edges once and all other used edges twice, with at least three incident triangles at each signed doubled vertex. For a quadrilateral only one sign of 3 occurs. For a hexagon the signs of $d_1,d_2,d_3$ are proportional to $(1,a,b)$: the alternating triple of rim rays surrounds the origin and gives the unique dependence. In particular the absolute components satisfy the strict triangle inequalities. We count necessary incidence patterns, without asserting realizability.

\newpage
\section{The end triangles}\label{sec5}
At a lifted triangle use its outward normal $n$ scaled so that
\[
 z=d\cdot n,\qquad S_i(n)=p_i\cdot n-h_{|i|}|z|,\qquad
 \max_i S_i(n)=1,\qquad B(n)=\norm{G^T n}\le1 .
\]
The maximum uses both signs. All three labels are active. Reversing the normal reverses all labels. The normals are bounded since $|n_j|\le1+(1+t)|z|$ and $D\to0$. If a doubled label is active, its fixed projected rim representation from Section~\hyperref[sec2]{2} gives
\[
 \sum_v w_v(1-S_v(n))\le 2t|z| ,
\]
by substitution of the axial discrepancy. Each vertex with weight bounded away from zero thus scores $1-O(tD)$. In the limit the weights are precisely the carrier coordinates since a boundary point of the octahedron has unique vertex weights.

\paragraph{Incidence data.}
For the vertex pair ($x=0$), orient cross faces to meet both $\{1,4\}$ and $\{2s,5s\}$ for $s=\pm1$. A member is isolated if present without its partner. The two end faces in each orientation contain $+3,-3$ respectively. For each group isolated both ways in both orientations, the ends do not consistently select different members in the same order in both orientations (reverse the order in the second group when $s=-1$). If isolation fails, only one group is affected. In the hexagon its two ends for $s=-a$ both use the extra member, and those for $-s$ both use the basis member.

For the edge case ($0<x\le\lambda$) take $s=1$. In the hexagon $a=-1$. Both signs of 3 appear with 5 at the ends. Both signs also appear with $-2$ and either 1 or 4. Two triangles incident at 4 have carrier unions $\{1,2,j\}$ and $\{1,-2,-j\}$ with $|j|=3$. These facts are checked in \texttt{routes.py}. The lift counts are
\begin{center}
\begin{tabular}{lrr}
Type & Hexagon & Quadrilateral\\\hline
Pair, all isolations &40&60\\
Pair, missing isolation &8&8\\
Incident edge &2&2
\end{tabular}
\end{center}
Call a group fully isolated if both members occur in isolation in each orientation. For a hexagon set $s=-a$. For a quadrilateral choose $s$ so that any missing isolation occurs in $-s$, defaulting to $+1$. The same extra/basis end rule holds for both rims. For the edge, choose ends containing $5$ in direction $s=1$ and $-2$ in direction $-s$, each with one of $1,4$ and one sign of 3. The selections of $1,4$ split in opposite orders. See \texttt{endpoints.py}.

Put $\delta=|d_3|$, $A=d_1+s d_2$, $C=d_1-s d_2$. Then $|A|<\delta$. For six vertices $|C|>\delta$ by the triangle inequalities. For four, $|d_1|+|d_2|<\delta$ since the projection of 3 lies strictly inside the rim diamond by $T^{-1}d=u$.
\newpage
\section{Score differences on the third-component scale}\label{sec6}
Use $h=\pm s$ for orientation, $k=n_3$ and $L=|\Delta n_1|+|\Delta n_2|$ for changes within one orientation. At pair cross normals, or the selected edge ends, the positive-weight estimate gives
\[
 (n_1,n_2)=(1,h)+O(|z|),\qquad |z|=O(|d_1+h d_2|+\delta).
\]
Indeed the error in the dot product is $O(D|z|)$ and can be absorbed. In particular $|z|=O(\delta)$ for $h=s$. End heights tend to $\pm1$.

\paragraph{Pairs.}
For each fully isolated group write $w=p_{\rm extra}-e_i$ for its displacement, $i=1,2$. Put $W=\max |w_3|$ over these groups. The score difference of extra minus basis is
\[
 f(n)=\eta w\cdot n-(h_{\rm extra}-h_i)|z|,\qquad
 \eta=1\ (i=1),\quad \eta=h\ (i=2).
\]
It takes both strict signs in each orientation, since an absent partner scores below $B(n)$ at isolation. Thus $|w_1+h w_2|\le O(W+tD)+O(D)\norm{w_{1:2}}$ for both signs, giving $\norm{w_{1:2}}=O(W+tD)$, where $w_{1:2}=(w_1,w_2)$.

For a group missing isolation the basis is active throughout $-s$. At both $s$ ends the extra is active and $f=O(t\delta)$ by positive weight. Subtracting there gives $|w_3|=O(t\delta)+o(\delta)$ for this group since $L=O(\delta)$ and $w=o(1)$.

In each group the maximum is the basis score plus $\max(0,f)$ and equals one. For the missing group in $-s$ use just the basis. Subtracting and using $|\Delta z|\le D L+\delta|\Delta k|$ gives
\[
 L\le o(1)L+O(\delta+W)|\Delta k|.
\]
Hence $k-h_3|z|$ increases strictly and $-k-h_3|z|$ decreases strictly with $k$. The two ends realize the extreme heights since those scores attain one there and are strictly smaller elsewhere. For a fully isolated group,
\[
 |\Delta f-\eta w_3\Delta k|
 \le O\big((W+tD)(\delta+W)+t\delta\big)|\Delta k|.
\]
If $W/(t\delta)\to\infty$ on a subsequence, the coefficient is $o(W)$. A maximizing group's difference is strictly monotone in each orientation. Both signs force a consistent split after accounting for $\eta$, excluded by Section~\hyperref[sec5]{5}. Thus $W=O(t\delta)$ and both signs give $|f|=O(t\delta)$ throughout each orientation by the same inequality.
\newpage
\paragraph{Edge.}
Use only the selected ends. For $w=p_4-e_1$, the opposite selections give both signs of $f$ in each orientation, so the same horizontal estimate holds with $W=|w_3|$. In orientation $s$, $L=O(\delta)$ and $|\Delta k|\to2$. In $-s$ subtract the active maxima for $1,4$ and the score of $-2$ as above. The same difference inequality follows for the two chords. Opposite orders exclude $W/(t\delta)\to\infty$, yielding $|f|=O(t\delta)$ at all four ends.

\paragraph{Common conclusion.}
Write $E=t\delta$. At each end the signed basis labels $1,2h,\pm3$ and at least one extra score $1-O(E)$. In orientation $s$ both extras do so, by the missing-group estimate or the active 5 in the edge case. For two fully isolated groups this holds in both orientations. The four-label obstruction gives $B(n)=1-O(E)$ at every end.

\section{Proof of Theorem 2}\label{sec7}
Write $n_\pm$ for the $s$ ends, $z_\pm=d\cdot n_\pm$ and $\bar n$ for their midpoint. The four common labels $1,4,2s,5s$ each score at least
\[
 1-O(E)+\tfrac12(|z_+|+|z_-|-|z_++z_-|)
\]
at $\bar n$. Since $B(\bar n)\le1$, the last term is $O(E)$ and $B(\bar n)\ge1-O(E)$. The parallelogram identity gives $\norm{G^T(n_+-n_-)}=O(\sqrt E)$. Also
\[
 n_\pm=(1+|z_\pm|)(1,s,\pm1)+O(E),\qquad
 z_\pm/(1+|z_\pm|)=A\pm d_3+O(DE).
\]
The right sides before errors have opposite signs. The smaller magnitude is $O(E)$ by the midpoint estimate (if a sign changes it is already $O(DE)$). Thus $\delta-|A|=O(E)$. Put $\sigma=\operatorname{sgn} A$, $w=g_1+s g_2$, $w'=g_1-s g_2$. Subtraction gives
\[
 g_3=-\sigma d_3 w+O(\sqrt E+D\delta),
\]
since $|z_+|-|z_-|=2\sigma d_3+O(E+D\delta)$ and the coefficient of $g_3$ is $2+O(\delta)$.

Suppose $\delta/t\to\infty$ along a subsequence. Then $g_3=-\sigma d_3 w+o(\delta)$. For a quadrilateral with two fully isolated groups repeat the argument in $-s$ to get $g_3=-\operatorname{sgn}(C)d_3 w'+o(\delta)$. This is impossible since both limiting vectors are unit with inner product $2\lambda-1$ strictly between $-1$ and $1$.
\newpage
\paragraph{Opposite ends for a hexagon.}
Keep individual lengths here, since $D$ may be much larger than $\delta$. Write $r_\pm=|d\cdot n'_\pm|$ at the $-s$ ends, $q=h_1d_1-s h_2d_2$, $v'=h_1g_1-s h_2g_2$. The basis scores give
\[
 r_\pm=|C\pm d_3+(q\pm h_3d_3)r_\pm+O(DE)|,\quad
 G^T n'_\pm=w'+r_\pm v'\pm(1+h_3 r_\pm)g_3+O(E).
\]
As $r_\pm=O(D)$, subtraction using the Lipschitz bound gives $|\Delta r|\le 2\delta+O(D)|\Delta r|+O(D\delta)=O(\delta)$. More precisely for $\epsilon_\pm=\operatorname{sgn}(C\pm d_3)$,
\[
 r_\pm=\frac{|C\pm d_3|}{1-\epsilon_\pm(q\pm h_3d_3)}+O(DE).
\]
This follows by solving without the error and using contraction. For a hexagon the signs agree, so $\Delta r=2\operatorname{sgn}(C)d_3+O(D\delta)$. The difference of squared norms is $O(E)$, and the vector sum is $2w'+o(1)$. Taking its product with the vector difference gives
\[
 w'\cdot g_3=-\operatorname{sgn}(C)d_3+o(\delta).
\]
This again contradicts $|w'\cdot w|\to|2\lambda-1|<1$.
Thus $\delta=O(t)$ for hexagons and for quadrilaterals with two fully isolated groups. We now treat all remaining cases under the same contradiction hypothesis $\delta/t\to\infty$.
\newpage
\section{The ten remaining quadrilaterals}\label{sec8}
Sign the second pair by $s$ and, if necessary, exchange the pairs so that the missing extra is 5. No exchange is needed for an edge. The following are the only incidence facts we need after this change, checked by \texttt{boundary.py} on eight pair entries and two edge entries:
\begin{enumerate}
\item The two ends in the positive orientation contain 5, one of $1,4$ and opposite signs of 3. There is a face $\{1,2,4\}$, called the middle face.
\item The opposite ends contain $-2$, one of $1,4$ and opposite signs of 3. The group $1,4$ splits at both pairs of ends.
\end{enumerate}
We reuse $\lambda$ for the first diagonal weight after exchange. Now $A=d_1+d_2$, $C=d_1-d_2$, $\sigma=\operatorname{sgn} A$. The mixed estimate of Section~\hyperref[sec7]{7} reads $g_3=-\sigma d_3(g_1+g_2)+o(\delta)$. Since $|C|<\delta$ and $D\asymp\delta$, the formula for $r_\pm$ gives $\Delta r=2\operatorname{sgn}(d_3)C+O(D\delta)$. The same squared-norm subtraction gives
\[
 C/\delta=\sigma(2\lambda-1)+o(1).
\]
In particular $|C|\le(1-c)\delta$ for some fixed $c>0$.

\paragraph{A lower bound from the opposite orientation.}
The projected rim representation is exactly
\[
 p_5=a e_1+b e_2+\tau d,\quad |a|+|b|\le1,\quad
 |\tau|\le t,\qquad b\to1-x>0.
\]
At the opposite ends $1,4,-2$ all score $1-O(t\delta)$ by Section~\hyperref[sec6]{6}. The two axial products have opposite signs and magnitudes at least $c\delta/2$ by the preceding estimate. At their midpoint each common score therefore exceeds $1+c\delta/4$ eventually. The midpoint norm $B$ is at most one. There the score of $-5$ is
\[
 S_{-5}=-a S_1+b S_{-2}+(b h_2-a h_1-h_5)|z|-\tau z.
\]
Here $S_1,S_{-2}=1+O(\delta)$ and $|z|=O(\delta)$. Writing $q_0=1-a-b\ge0$, it follows that
\[
 S_{-5}\ge S_{-2}-2a-q_0-O((|a|+q_0+t)\delta).
\]
At either positive end $S_5=1$ and both basis deficits are $O(t|z|)$ by positive weights. Substitution gives $q_0=O(t\delta)$ since $a h_1+b h_2-h_5=-q_0+O(t)$. Thus $a\ge c_1\delta$ for some $c_1>0$: otherwise the four-label obstruction fails (use $2a\ge-q_0$).
\newpage
\paragraph{An upper bound from the middle face.}
Choose the sign of the axial variable $y=\pm z$ to make its middle value $m$ nonnegative. Write the two end values as $-l,r$ with $l,r>0$. Indeed at the ends $z=A\pm d_3+O(D|z|)$ by the basis deficits, and $|A|<\delta$. Let $U_i=1-S_i$ for $i=1,2$. At all three witnesses
\[
 S_5=1+F(y)-aU_1-bU_2,\qquad
 F(y)=-q_0+(a h_1+b h_2-h_5)|y|\pm\tau y .
\]
The slopes are $O(t)$. At the ends $F=aU_1+bU_2>0$ since label 2 is absent and $a,b>0$. At the middle $U_1=U_2=0$ and $1+F(m)<B(n_m)\le1$. Thus $0\le m<r$, $q_0=O(t\min(l,r))$ and
\[
 -F(m)\le q_0(1-m/r),\qquad F(r)=O(t(r-m)),\qquad m F(r)\le q_0(r-m).
\]
Set $\theta=(m+l)/(r+l)$ and $K=(1-\theta)l>0$. Uniformly even when one interval collapses,
\[
 -F(m)=O(tK),\qquad \theta F(r)=O(tK).
\]
Indeed $\min(l,r)(1-m/r)\le2K$. If $m\le l$, use $\theta(r-m)\le2K$ with the slope bound on $[m,r]$. For $m>l$ use $\theta l(r-m)/m\le2K$ with the last inequality above.

Take $N=(1-\theta)n_{-l}+\theta n_r$. Its axial product agrees with that of $n_m$. The averaged deficits $\bar U_i$ are $O(tK/a)$: at the left end use $U_i=O(tl)$, at the right use positivity and $b$ bounded below. Consequently
\[
 N_i-(n_m)_i=2h_iK-\bar U_i=2K+o(K)\quad(i=1,2),
\]
because $t/a\to0$. The third difference is $O(K)$ by the equal axial products and $D=O(\delta)$. As $g_3=o(1)$ and $G^T n_m=g_1+g_2+o(1)$, the supporting inequality for the norm gives
\[
 1\ge B(N)\ge B(n_m)+
 \frac{G^T n_m}{B(n_m)}\cdot G^T(N-n_m)
 >1-O(tK)+(2+o(1))K.
\]
This is impossible. Equivalently the middle comparison requires $a=O(t)$, incompatible with the opposite orientation under $\delta/t\to\infty$.
\newpage
\section{Radius and scope}\label{sec9}
Thus $\delta=O(t)$ in all cases, and Section~\hyperref[sec7]{7} gives $\norm{g_3}=O(t)$.
\paragraph{Returning to the original radius.}
Since $g_i\cdot c_j=M\delta_{ij}$ for basis indices, $R\norm{g_3}\ge M$. To cover $M\le1$, put $v=c_3/\norm{c_3}$. The projection $u_\perp$ of $u$ onto $v^\perp$ has norm $O(MD)$ by $g_i\cdot u=Md_i$ and the uniformly independent first two rows. Thus $|u\cdot v|\ge1/2$ eventually and
\[
 M/\norm{c_3}=|g_3\cdot v|\le2(M\delta+\norm{g_3}\norm{u_\perp})=O(Mt).
\]
This proves Theorem~\hyperref[thm2]{2}. \hfill$\square$

\paragraph{Scope.}
The conclusion covers every rim pattern in the vanishing-axis regime with limiting metric of rank at least two. This includes height limits on the boundary of the unit half-length. The constants need not remain uniform as the positive diagonal weights approach zero. A hypothetical sequence with $tR\to0$ must, upon extraction, have either a nonzero limiting transformed axis or a vanishing axis with rank-one limiting metric. The trace identity excludes rank zero in the latter regime.
\paragraph{Boundary checks.}
The file \texttt{boundary.csv} records the one-based data row of each remaining lift, the sign used on the second pair, the exchange indicator and the label selected with 5 and positive 3. An exact rational sample test of the interpolation inequalities accompanies the incidence checks. The uniform bounds follow from the argument in Section~\hyperref[sec8]{8}.
\paragraph{Finite calculations.}
The archive contains \texttt{carriers.csv} for the twelve carrier types, \texttt{contact.csv} for the 24 tests and \texttt{lifts.csv} for the necessary signed triangle patterns. In the first file B denotes a negative second index. In the second file side is the sign of the weight difference in Section~\hyperref[sec4]{4}, or zero if no comparison is needed. Faces are indexed before any filtering. The two nonempty rows for the incident edge overlap, so the lift test takes their union.

The primary code eliminates binary columns and uses vertex membership to identify forced faces. The independent calculation matches partial boundaries and checks triangle membership by exact signed areas with collinear cases included. Equal positive weights and edge weights $1/4,1/2,3/4$ are representatives of the comparison classes because the membership criterion depends only on the comparison. The lift test works modulo simultaneous reversal. The finite checks do not verify the analytic estimates or the cited disk construction. ChatGPT assisted extensively in the mathematics, writing and verification code.
\newpage
\section{Rank one and a margin-dependent bound}\label{sec10}
Now take $D\to0$ with $\operatorname{rank}H^*=1$. The eight equalities of Section~\hyperref[sec3]{3} still give a diagonal matrix of trace one. The contact test of Section~\hyperref[sec4]{4} becomes particularly simple. For the sole positive index $j$, a compatible triangle qualifies by strict separation unless one of its points is the signed vertex on axis $j$ in the limit. This follows from extremality of that vertex. The numbers of surviving supports after adjoining these forced faces are
\begin{center}
\begin{tabular}{lrrr}
Carriers of $4,5$ & $j=1$ & $j=2$ & $j=3$\\\hline
$1,1$ &426&0&0\\
$1,2$ &512&512&0\\
$1,12$ &8&0&0\\
$1,23$ &54&0&0
\end{tabular}
\end{center}
Exchange pairs in the second row if necessary. Thus $H^*=e_1e_1^T$. With a four-vertex rim take the other rim axis to be 2. This is possible because every doubled carrier must be supported on rim axes. In the last row only a hexagon is possible.

\begin{thm}\label{thm3}
For every such sequence, $M^2=O(tDR^2)$. In the first column of counts below marked A we have the stronger $M^2=O(tR)$. In column B, if $tR\to0$ and $M$ stays bounded below, two absolute components of $d/D$ approach $1/\sqrt2$ and the other approaches zero, after extraction.
\end{thm}
\begin{center}
\begin{tabular}{lrrrr}
Carriers & Rim & A & B & Excluded\\\hline
$1,1$ &6&128&16&0\\
$1,1$ &4&78&0&0\\
$1,2$ &6&48&0&52\\
$1,2$ &4&68&0&24\\
$1,12$ &6&2&0&0\\
$1,12$ &4&2&0&0\\
$1,23$ &6&4&8&0\\\hline
Total &&330&24&76
\end{tabular}
\end{center}
These are signed lifts counted with their carrier types, prior to any realizability test beyond the stated filters.

\paragraph{Exclusion for $1,2$.}
Fix an orientation and a sign of 3. Two end normals would have both group maxima equal to one and the same third label active. The group maxima differ from the respective signed basis coordinates by functions of Lipschitz constant $o(1)$, as does the third score. Subtracting gives $\norm{\Delta n}\le o(1)\norm{\Delta n}$. Identical normals for distinct triangles violate the four-label obstruction. This excludes the 76 entries with repeated ends.
\newpage
\section{Proof of Theorem 3}\label{sec11}
For any two normals write $Z=|d\cdot\Delta n|$. Two useful consequences of duality are
\[
 MZ\le\norm{G^T\Delta n},\qquad
 M|\Delta n_k|\le R\norm{G^T\Delta n}
\]
by testing against $u$ and $c_k$.

\paragraph{Two pairs and incident edges.}
The 116 remaining pair entries and four incident edges reproduce exactly the end data of Section~\hyperref[sec5]{5}, as checked against the signed list. Sections~\hyperref[sec6]{6} and \hyperref[sec7]{7} through the first midpoint estimate use no positive lower bound on either diagonal weight. Hence for the selected ends $|\Delta n_3|\to2$ and $\norm{G^T\Delta n}=O(\sqrt{t\delta})$. Also $Z\ge\delta$ eventually by the formula for $z_\pm/(1+|z_\pm|)$ and the unit Lipschitz constant of this scalar map. Multiplying the two dual bounds gives $M^2=O(tR)$ since $\delta>0$.

\paragraph{A common construction for the other entries.}
Take $j\in\{2,3\}$, $k=5-j$ and a sign $\epsilon$. Use the two normals with basis scores for $1,\epsilon j,\pm k$ exactly one. For the corresponding sign vector $v$, the equation $n_i=v_i(1+h_i|d\cdot n|)$ is a contraction for small $D$, with solution $n=v+O(D)$. Every doubled score is at most $1+O(tD)$ by the projected rim representation. Hence $B(n)\le1+O(tD)$ by the margin identity.

Call a repeated label $i$ available on this edge if its projected weights outside $\{1,\epsilon j\}$ total $O(tD)$. Its score is then $1-O(tD)$ or higher at both normals. To certify availability, for every other signed rim vertex $v'$ find a lifted triangle containing $i,-v'$ after possible reversal. At its normal $v'$ has deficit at least two, so the weighted deficit estimate of Section~\hyperref[sec5]{5} applies. The vertex $-1$ can also be discarded directly since label $i$ limits to $e_1$ and its active normals have first coordinate tending to one. The pair of normals is usable in either situation:
\begin{enumerate}
\item Both 4 and 5 are available repeated labels. At the midpoint the four common scores for $1,\epsilon j,4,5$ are at least $1-O(tD)$ by concavity.
\item One repeated label $i$ is available and the triple $1,\epsilon j,i$ cannot qualify. This is certified by boundary nullity above one after adding the triple to the support and forced faces. The three common scores are again at least $1-O(tD)$.
\end{enumerate}
In either case the midpoint has $B\ge1-O(tD)$ by the respective obstruction. The parallelogram identity yields $\norm{G^T\Delta n}=O(\sqrt{tD})$.
\newpage
\paragraph{Coverage and the physical estimates.}
In the $1,1$ case, among signed axes $\pm2,\pm3$ at most one incidence required for availability is missing across both repeated labels. Ignore nonrim vertices in this test. If none is missing we can vary either coordinate. Otherwise keep the exceptional signed coordinate fixed and vary the other. For 80 hexagonal entries a forbidden triple also permits varying the exceptional coordinate. In the $1,23$ case label 4 is available on every edge and at least one forbidden triple exists. Four entries allow both varying coordinates. The exact choices and tests are recorded in the accompanying calculations.

For each usable pair $|\Delta n_k|\to2$, so $M^2=O(tDR^2)$. If both varying coordinates are available, choose the larger of $|d_2|,|d_3|$. It is comparable to $D$ by the rim inequalities. The same holds when only coordinate 3 is available on a quadrilateral. Then $Z=|2d_k+O(D^2)|$ up to orientation, so $Z\asymp D$. Multiplying the two dual bounds gives $M^2=O(tR)$. This also implies the weaker estimate since $1\le\sqrt3 RD$.

For the remaining 24 hexagonal entries, $tR\to0$ implies $t=o(D)$. If $\liminf M>0$, then $Z=O(\sqrt{tD})=o(D)$ and $d_k=o(D)$. The strict triangle inequalities give $\big||d_1|-|d_j|\big|<|d_k|$, proving the stated limit. \hfill$\square$

\paragraph{Reproduction and limitations.}
The file \texttt{rankone.csv} gives the twelve contact counts. In \texttt{chords.csv}, the names same, pair, near and far denote the four rows of Section~\hyperref[sec10]{10} in order. Mixed entries use the orientation in the sign column. For fixed and combined entries the signed index is the exceptional vertex allowed in the weight estimate. Combined entries also have a forbidden triple in the other direction. Both denotes unrestricted availability, two denotes forbidden triples in both directions and forbidden gives one signed fixed index. Reject marks repeated ends. The independent audit rebuilds supports and signs, then searches for usable pairs directly. It checks the counts and matches the mixed entries to the earlier list.

If $M$ is bounded below, the universal rank-one estimate forces $R\sqrt t\to\infty$ since $D\to0$. It does not give an unconditional exponent for $F(t)$. In particular a shrinking margin remains possible in the estimates, and the nonvanishing-axis regime is separate.

\newpage
\section{A bound for every rank-one entry}\label{sec12}
\begin{thm}\label{thm4}
Under the rank-one hypotheses of Section~\hyperref[sec10]{10}, $M^2=O(tR)$ for every entry. If $tR\to0$, then $M\to0$. In the labels of Section~\hyperref[sec10]{10}, along such a sequence,
\[
\begin{array}{ll}
\text{six rim vertices:}& |d_2|+|d_3|-|d_1|=o(D),\\
\text{four rim vertices:}& (|d_1|,|d_2|,|d_3|)/D\to (1,0,1)/\sqrt2.
\end{array}
\]
\end{thm}
The first assertion requires only the 24 entries of column B. Sign the basis so $d_i>0$ in these hexagons and sign the repeated labels to limit to $e_1$. Write $j$ for the fixed index in Section~\hyperref[sec11]{11}, $k=5-j$ and $\eta=d_k$. Thus $|d_1-d_j|<\eta$. We exclude the eight opposite-edge entries directly below. For the sixteen repeated-vertex entries we find two normals with
\[
 |\Delta n_k|\to2,\qquad |d\cdot\Delta n|\asymp\eta,\qquad
 \norm{G^T\Delta n}^2=O(t\eta).
\]
The two dual inequalities of Section~\hyperref[sec11]{11} then give $M^2\eta=O(t)$ and $M^2/R^2=O(t\eta)$, whose product proves the claim.

\paragraph{Sixteen entries with three centers at one vertex.}
For some ordering $i,b$ of $4,5$, the triangles are
$\{i,-j,k\},\{i,-j,-k\},\{1,b,-j\}$. Here and below these are selected triangles up to reversal. Use the normals of Section~\hyperref[sec5]{5}. Set $x=n_k$. Since $-j$ and a member of $\{1,4,5\}$ are active, $n_1=1+O(|z|)$ by positive weight, and $n_j=-1-h_j|z|$. Hence $|z|=O(\eta)$ by absorption.

For $a\in\{1,4,5\}$ write the constraint $S_a\le1$ as
\[
 n_1\le L_a(x,z)=A_a+B_a x+C_a|z|,\qquad
 (A_a,B_a,C_a)=\frac{(1+p_{aj},-p_{ak},h_a+h_jp_{aj})}{p_{a1}},
\]
where $p_{al}$ is coordinate $l$ of $p_a$. In particular $C_a-A_a=O(t)$ and $B_a=o(1)$. At each witness $n_1=\min_a L_a$. Between any two, subtraction gives $|\Delta n_1|\le o(1)|\Delta x|+O(|\Delta z|)$ and $|\Delta z|\le O(D)|\Delta n_1|+O(D)|\Delta z|+\eta|\Delta x|$. In fact the first error can be controlled without comparing $D$ to $\eta$, as follows.
\newpage
For $a=1,b$, $L_i-L_a$ is strictly negative at both ends and positive at the third witness by the four-label obstruction. Hence
\[
 |A_i-A_a|\le O(|B_i-B_a|+t\eta)
\]
by evaluating at opposite signs and absorbing $O(\eta)|A_i-A_a|$. Put $W=\max_a|B_i-B_a|$. Since $B_1=0$, the previous subtraction now gives
\[
 |\Delta z|\le O(\eta+DW)|\Delta x|.
\]
The functions $\pm x-h_k|z|$ are strictly monotone in the indicated senses, so the third witness lies strictly between the ends. If $W/(t\eta)\to\infty$, the term involving $|z|$ in the maximizing difference varies by at most
\[
 O((W+t)(\eta+DW))|\Delta x|=o(W)|\Delta x|.
\]
That difference would be strictly monotone, impossible. Thus $W=O(t\eta)$ and all three repeated scores at the ends are $1-O(t\eta)$. Now $\Delta n_1,\Delta n_j=O(\eta)$, so $|d\cdot\Delta n|=(2+o(1))\eta$. At the midpoint the three repeated labels and $-j$ give the required norm estimate by concavity and the parallelogram identity.

\newpage
\paragraph{Eight entries with the opposite edge.}
Sign 5 so that $p_5\to(1-\lambda)e_j-\lambda e_k$ with $0<\lambda<1$. The two triangles needed here, up to reversal, are
\[
 Q=\{1,j,-k\},\qquad T'=\{1,j,5\}.
\]
Their existence in each of the eight entries follows from the signed columns listed in \texttt{edge27.csv}. We use only the two shared active basis labels and the limiting sign of the coefficient on axis $k$. In fact the two normals both have $k$ coordinate tending to $-1$ by the positive-weight rule.

Write $x=n_k$ and take differences between the two witnesses. Since $S_1=S_j=1$ at each of them,
\[
 n_1=1+h_1|z|,\qquad n_j=1+h_j|z|,\qquad
 \Delta z=(d_1h_1+d_jh_j)\Delta |z|+d_k\Delta x .
\]
For $t\le1$ and $D\le1/8$ this gives $|\Delta z|\le2D|\Delta x|$ by $|\Delta |z||\le|\Delta z|$. No sign condition on the two axial products is needed. If $\Delta x=0$, the normals coincide, which would put four labels at score one with $B\le1$.

Otherwise order the witnesses so $\Delta x>0$. Writing $p_{5i}$ for coordinate $i$ of $p_5$ gives
\begin{align*}
 \Delta S_{-k}&=-\Delta x-h_k\Delta |z|,\\
 \Delta S_5&=p_{5k}\Delta x+
 (h_1p_{51}+h_jp_{5j}-h_5)\Delta |z| .
\end{align*}
Both changes are strictly negative eventually. Indeed the absolute coefficient of $\Delta |z|$ in the second equation is at most ten once $|p_{51}|,|p_{5j}|\le2$. Take $p_{5k}<-\lambda/2$ and $D<\lambda/40$. These bounds hold along the extracted sequence even for a small fixed edge weight. At the witness with larger $x$, one of these two scores equals one. At the smaller $x$ it would exceed one, contradicting the normalization. This eliminates all eight entries and completes the margin estimate in Theorem~\hyperref[thm4]{4}.

\paragraph{Scope of the incidence check.}
The common basis pair is essential to the difference equations. The two face indices are one-based positions in the signed triangle list, with reversal allowed separately. The check uses the signs of the carrier vertices to determine the forced limiting coordinates. The comparison also applies with either sign of label 5 after orienting its carrier as above.

\newpage
\section{A necessary axis limit even for vanishing margins}\label{sec13}
Suppose $tR\to0$. Then $M\to0$ and $t=o(D)$ since $1\le\sqrt3 RD$. Sign all basis vectors to make $d_i\ge0$. For every $v=(1,s,r)$ with $s,r=\pm1$,
\[
 B(v)=1-|d\cdot v|+O(tD).
\]
Indeed for the two-pair and incident-edge types the four ends have the three signed basis scores and $B$ within $O(tD)$ of one by Section~\hyperref[sec6]{6}. For the other types use the canonical normals of Section~\hyperref[sec11]{11}. At least one repeated label is available at every corner: in the same-vertex case one label has no missing rim incidence, and in the opposite-edge case 4 has none. The four-label obstruction gives the lower bound, and the margin identity gives the upper bound. In all cases $n=(1+|z|)v+O(tD)$ and $z/(1+|z|)=d\cdot v+O(tD^2)$, proving the formula.

In addition, for at least one $k=2,3$ we have $\norm{g_k}=O(D)$. Indeed the selected pair of Section~\hyperref[sec11]{11} varies coordinate $k$ by $2+o(1)$ and the others by $O(D)$, with transformed difference $O(\sqrt{tD})=o(D)$. Take $k=3$ for a quadrilateral. Since both rows tend to zero, $g_2\cdot g_3=o(D)$. Square the corner formula, multiply by $sr$ and average:
\[
 2g_2\cdot g_3=2d_2d_3-2L+O(tD),\qquad
 L=\tfrac14\sum_{s,r=\pm1}sr\,|d_1+s d_2+r d_3|.
\]
Thus $L=o(D)$. For six vertices the triangle inequalities give $2L=d_2+d_3-d_1$. For four vertices $d_3>d_1+d_2$ gives $L=d_2$. In the latter case the selected chord varies coordinate 3 with the other signs fixed. The midpoint argument also gives $d_3-|d_1+s d_2|=O(tD)$, as detailed below.
\newpage
For the two-pair and incident-edge types this is the kink estimate of Section~\hyperref[sec7]{7} with the selected orientation after signing. For the other quadrilaterals both repeated labels are available on at least one edge varying 3. Use that edge. Its four common scores at the midpoint are at least
\[
 1-O(tD)+\tfrac12(|z_+|+|z_-|-|z_++z_-|).
\]
The midpoint has $B\le1+O(tD)$, so the last term is $O(tD)$. The formula for $z/(1+|z|)$ at the two ends gives the assertion, including the case in which an error changes a sign. Consequently $d_3-d_1=o(D)$, proving Theorem~\hyperref[thm4]{4}. \hfill$\square$

\paragraph{A sharper estimate with two varying coordinates.}
For the 202 entries marked two in \texttt{axis.csv}, Section~\hyperref[sec11]{11} supplies usable canonical pairs in both coordinate directions. In those cases $L=O(tD)$. To see this, project onto $g_1^\perp$ and denote the projected rows by $b_i$. The two difference estimates imply
\[
 \norm{b_2}+\norm{b_3}\le O(\sqrt{tD})+
 O(D)(\norm{b_2}+\norm{b_3}).
\]
Hence the squared transverse contribution at each corner is $O(tD)$. The component of $G^Tv$ along $g_1/\norm{g_1}$ tends to one, so its difference from $B(v)$ is $O(tD)$. Its signed average with weights $sr$ vanishes by linearity, proving the bound.

\paragraph{Audit and remaining cases.}
The file \texttt{axis.csv} references one-based data rows of \texttt{chords.csv}. Its methods are two varying coordinates (202), the selected mixed orientation (120), a single quadrilateral direction (8), and the repeated-vertex (16) and opposite-edge (8) tests of Section~\hyperref[sec12]{12}. The new checks verify the signed incidences and forbidden triples independently of the analytic estimates. The stronger margin bound supersedes the column B estimate in Section~\hyperref[sec10]{10}. It does not exclude $M\to0$. Sections~\hyperref[sec14]{14}--\hyperref[sec19]{19} resolve the quadrilateral case under these axis limits.

\newpage
\section{A test at zero axial product}\label{sec14}
\begin{thm}\label{thm5}
Assume the rank-one regime of Theorem~\hyperref[thm4]{4}, a quadrilateral rim and $tR\to0$. Of the 148 quadrilateral entries, at most 50 remain, all with two distinct repeated vertices. With suitable signs and $d_3=\delta>0$,
\[
 |d_1-\delta|+|d_2|=O(t),\qquad
 \norm{c_4-c_1}+\norm{c_5-c_2}=O(tR),\qquad
 \norm{\delta(c_1+c_3)-u}=O(tR).
\]
For 42 entries the first two bounds improve to $O(t\delta)$ and $O(t\delta R)$ respectively, and $\norm{c_1+c_3-u/\delta}=O(tR)$.
\end{thm}

Choose $u$ so $d_1>0$ and sign label 3 so $d_3>0$. Write $s=\pm1$ and $\ell_s=\delta-d_1-sd_2$. Then $0<\ell_s=o(\delta)$ by Theorem~\hyperref[thm4]{4}. The disk with $z<0$ is one of the two simultaneous sign choices in the list, since reversing the axis reflects the disk through the origin. Its apex is $-3$ by the rim diamond inequality or direct comparison at projection 3. We test both choices. For a repeated label or other doubled point write
\[
 c_i=a_i c_1+b_i c_2+\tau_i u,\quad |a_i|+|b_i|\le1,\quad |\tau_i|\le t .
\]
The projection coordinates are $(a_i,b_i)$. A signed label uses its signed coordinates. Define $q_i^s=1-a_i-sb_i$.

For three centers limiting to vertex 1, consider triangles containing $2s$ and a member of $\{1,4,5\}$. Otherwise use triangles meeting $\{1,4\}$ and $\{2s,5s\}$. These are the cross triangles here. At a negative cross witness,
\[
 n_1=1+h_1|z|+O(t|z|),\qquad
 n_2=s(1+h_2|z|)+O(t|z|)
\]
by the positive-weight rule. Since $n_3\ge-1-h_3|z|$, we obtain $|z|\le\ell_s+O(D|z|)$. Hence every participating signed extra satisfies $q_i^s=O(t\ell_s)$ by the rim deficit bound: all rim vertices outside $1,2s$ have deficit at least one. At the negative end containing $-3$, present in each orientation, $|z|=(1+O(D))\ell_s$.

\newpage
\paragraph{Why the loss must be large for some extra.}
In this regime $g_3=-\delta g_1+o(\delta)$. Indeed subtract the selected ends varying coordinate 3 in Section~\hyperref[sec13]{13}. Their first coordinate difference is $2\delta+o(\delta)$, their second difference is $O(\delta)$, and their transformed difference is $O(\sqrt{t\delta})=o(\delta)$.
Set $N_s=(1,s,-(d_1+s d_2)/\delta)$, so $d\cdot N_s=0$. From the negative end $n$ to $N_s$ the first coordinate changes by $-(1+o(1))\ell_s$, the second by $O(\ell_s)$, and the third by $\ell_s/\delta+O(\ell_s)$. Consequently
\[
 G^T(N_s-n)=-2\ell_s g_1+o(\ell_s),\qquad B(N_s)\le1-(2+o(1))\ell_s
\]
since $G^Tn=g_1+o(1)$ and $B(n)\le1$. The errors here are relative to $\ell_s$, even if the two losses have different orders. At $N_s$ the two basis scores equal one and each extra scores $1-q_i^s$. Thus two different extras cannot occur across the negative cross triangles of the same orientation. When one occurs, the other has loss at least $\ell_s$ for all large stages, with the sign appropriate to the group.

\paragraph{Signed enumeration.}
The program \texttt{quad.py} tests both choices of negative disk per row. The table counts oriented entries. The following sections justify the tests beyond the zero-product exclusion.
\begin{center}
\begin{tabular}{lrrrr}
Type & Entries & Zero test & Further excluded & Left\\\hline
Same vertex &156&96&60&0\\
Distinct, fully isolated &120&78&0&42\\
Distinct, missing isolation &16&8&0&8\\
Incident edge &4&2&2&0\\\hline
Total &296&184&62&50
\end{tabular}
\end{center}
The 50 surviving signs belong to 50 different original rows. Thus 98 original entries are excluded. The count makes no assertion that all remaining lifts can occur.

\paragraph{Disk geometry used below.}
If an interior label $b$ has exactly the three incident triangles formed with pairs from $1,i,A$, its projection lies inside their triangle, by the triangulated disk. Write its barycentric coefficients at $i,A$ as $\mu,\nu$. For the negative disk $A=-3$, the projected losses of $A$ are $\ell_s/\delta$ and its axial coefficient is $-1/\delta$. For the positive disk $A=3$, the losses are $1+(d_1+s d_2)/\delta\to2$ and its axial coefficient is $1/\delta$.

\newpage
\section{Excluding three centers at the same vertex}\label{sec15}
If the negative disk has the three incident triangles just described, $\nu=O(t\delta)$. Indeed the lift toward $-u$ adds $-h$ in that direction. Its height at $b$ must dominate the interpolated heights. The apex contributes $\nu/\delta$ before length corrections, the remaining axial coefficients are $O(t)$ and the half-lengths differ by at most $t$. In 32 entries, for some $s$ and $\{i,b\}=\{4,5\}$, $i$ occurs in a negative cross triangle with $2s$ and $b$ has this negative disk neighborhood. Hence
\[
 q_b^s=\mu q_i^s+\nu\ell_s/\delta=O(t\ell_s),
\]
contradicting the zero test.

In the other 28 entries $i$ occurs with $2s$ and $b$ with $-2s$ on the negative disk. Thus $q_i^s=O(t\ell_s)$, $q_b^s\ge\ell_s$, and the reverse inequalities hold with $i,b$ interchanged at $-s$. To compare the positive cross triangles use $y=z/(1+h_2z)$ and $U=1+h_1 z-n_1$. At a positive witness with $2s$ active, $U/(1+h_2z)$ is the maximum of zero and the two lines
\[
 H_v y-Q_v^s,\qquad Q_v^s=q_v^s/a_v,\qquad
 H_v=(a_v(h_1-h_2)+h_2+\tau_v-h_v)/a_v,\quad v=i,b .
\]
This is direct substitution in the scores, with $a_v\to1$. The slopes are independent of $s$. A participating extra attains the maximum.

\paragraph{Twelve switches and eight ordering contradictions.}
If $b$ participates at $s$, then $H_b>H_i$ since $Q_b^s>Q_i^s$. In 12 entries $i$ also participates at $-s$, giving the opposite inequality. In eight more, $\{1,2s,b\}$ occurs and the positive end is $\{i,2s,3\}$. The end has larger $y$: on this cross set $n_1$ is a minimum of affine functions of $z$ with bounded slopes, $n_2=s(1+h_2 z)$, and $n_3-h_3 z=(z-d_1n_1-d_2n_2)/\delta-h_3z$ increases strictly. It attains one only at the end. The advantage of $b$ over $i$ therefore increases from a strictly positive value, contradicting the end assignment.

\newpage
\paragraph{Eight positive disk neighborhoods.}
Here the positive ends at $s,-s$ contain $1,i$ respectively along with the signed second label and 3. Both end values of $y$ are asymptotic to $2\delta$. Therefore $H_i\le Q_i^s/y_s$ and $H_i\ge Q_i^{-s}/y_{-s}$. This gives $\ell_{-s}=O(t\ell_s)$. But $b$ has the three positive triangles with neighbors $1,i,3$. Its two losses are convex combinations with the same coefficients. As the two apex losses tend to two, $q_b^s\le q_i^s+2q_b^{-s}$ by nonnegativity. Thus $\ell_s\le O(t\ell_s)+O(t\ell_{-s})$, impossible.

\section{Recovery of the two physical pairs}\label{sec16}
For the ten edge or missing-isolation entries before the zero test, use the labeling of Section~\hyperref[sec8]{8}, exchanging pairs there only as needed. The upper estimate $a=O(t)$ of that section still holds. To clarify its use, $|a|+|b|\le1$, $b$ has a positive limit and $q_0=O(t\delta)$ by the end scores. Thus $a\ge-q_0/2$. If $a/t\to+\infty$, the middle-face argument applies directly: both basis deficits at the interpolated point, after averaging the endpoints, are $O(tK/a)=o(K)$. The supporting product still gains $(2+o(1))K$, because the limiting sum of the first two rows has norm one even when one row vanishes. The lower estimate from the opposite orientation in Section~\hyperref[sec8]{8} is not needed. This excludes the incident edge, where $a$ has positive limit.

In the missing-isolation case $b=1+O(t)$. The missing extra therefore differs from its basis point by $O(t)$ in transformed coordinates. The other extra differs by $O(t\delta)$ by Section~\hyperref[sec6]{6}, since $D\asymp\delta$. At both pairs of ends all four common scores in each orientation are now at least $1-O(t)$. The midpoint argument gives $\delta-|d_1\pm d_2|=O(t)$ for both signs. For fully isolated pairs both point errors and both midpoint errors are $O(t\delta)$ instead. Return to the original labels with $d_1\sim\delta$ and $d_2=o(\delta)$. The two estimates give the claimed rates for $|d_1-\delta|+|d_2|$.

Finally $\norm{T^{-1}}\le\sqrt3 R$ converts the point errors to physical distances, and $u=d_1 c_1+d_2 c_2+\delta c_3$ gives the axis estimates. This proves Theorem~\hyperref[thm5]{5}. \hfill$\square$

\paragraph{Scope.}
The table \texttt{quadrilateral.csv} gives both signs per row of \texttt{chords.csv}. A separate verifier checks the indicated incidence certificates. The remaining pairs may still have unequal transverse scales or unbounded heights. We use these restrictions in the contradiction argument that follows.

\newpage
\section{Quadrilateral lower bound without a margin floor}\label{sec17}
\begin{thm}\label{thm6}
In the generic reduction of Section~\hyperref[sec2]{2}, suppose $D\to0$ and the rim has four vertices. Then $\liminf tR>0$, with no lower bound assumed on $M$.
\end{thm}
Suppose to the contrary that $tR\to0$ on a subsequence. Extract limits as before. Theorem~\hyperref[thm2]{2} and the trace identity leave only rank one, so we may use the 50 entries of Theorem~\hyperref[thm5]{5}. In particular $d_1\sim\delta=d_3>0$, $d_2=o(\delta)$, and $t=o(\delta)$ since $1\le\sqrt3 RD$.

\paragraph{Fixed axial product.}
Instead of dividing physical distances by the shrinking margin, vary the first two normal coordinates while keeping $z=d\cdot n$ fixed. Put
\[
 w=g_3/\delta,\quad v_i=g_i-d_i w\quad(i=1,2),\qquad
 G^Tn=n_1v_1+n_2v_2+zw .
\]
By Section~\hyperref[sec14]{14}, $w=-g_1+o(1)$, $v_1=g_1+o(1)$, $v_2=o(1)$. Define
\[
 \beta=\norm{v_2}^2,\quad A=v_1\cdot v_2,\quad C=w\cdot v_2,\quad
 P=\beta+|A|+\delta|C|.
\]
Here $\beta>0$ at every finite stage by invertibility. There is no uniform lower bound on $\beta$. For $h=\pm1$ define
\[
 X_h(z)=(1+h_1|z|)v_1+h(1+h_2|z|)v_2+zw .
\]
This vector corresponds to scores one for $1,2h$. For $|z|\le 3\delta$ its norm tends uniformly to one and $|X_h(z)\cdot v_2|=O(P)$. If the first two normal coordinates change by $x,y=o(1)$ at fixed $z$, the squared norm changes by $O(|x|+P|y|)$ by expansion.

\paragraph{Projected deficits.}
Use $p_4=a e_1+b e_2+\tau d$ and $p_5=c e_1+e e_2+\rho d$ with $a,e\to1$, $|\tau|,|\rho|\le t$. Write
\[
 q_h=1-a-hb,\quad p_h'=1-e-hc,\quad Q=\max_h q_h,
 \qquad H=a(h_1-h_2)+h_2+\tau-h_4 .
\]
Both deficits are nonnegative. In particular $|b|\le Q/2$. Theorem~\hyperref[thm5]{5} and Section~\hyperref[sec16]{16} give $Q,p_h'=O(t)$, improved to $O(t\delta)$ for the fully isolated entries. Indeed the transformed displacement is $O(t)$ or $O(t\delta)$ and the axial discrepancy contributes $O(t\delta)$.
\newpage
\section{The signed witnesses and the scale of the first pair}\label{sec18}
At a cross triangle of orientation $h$, define $U_1=1-S_1$, $U_2=1-S_{2h}$. Both are nonnegative and $O(t|z|)$ by positive weights. At $z\ge0$ substitution yields
\[
 S_4=1+H z-q_h(1+h_2 z)-aU_1-hbU_2 .
\]
At either sign of $z$, when $U_1=U_2=0$ we have
$S_{5h}=1-p_h'+O((t+p_h')|z|)$. Thus at any cross witness with $5h$ active, $p_h'=O(t|z|)$.

\paragraph{Incidence certificates.}
Choose $s=\pm1$ so 4 occurs at a negative cross witness of orientation $s$. The following additional facts suffice. Signs $+,-$ on witnesses refer to $z$. In the table $s$ multiplies the indicated label, and the apex signs are normalized as in Section~\hyperref[sec14]{14}.
\begin{center}
\begin{tabular}{crl}
Class & Count & Required incidences\\\hline
D &42& Positive $\{1,2s,5s\}$, and 4 at a positive cross witness\\
  && and at a cross witness of orientation $-s$ (either sign).\\
A &4& Negative $\{4,2s,-3\}$, positive $\{1,2s,5s\},\{4,5s,3\}$.\\
B &4& Positive $\{1,2s,3\},\{1,4,-2s\}$, negative $\{1,-5s,-3\}$.
\end{tabular}
\end{center}
All these facts and both ends in both orientations are checked in the archive. By Section~\hyperref[sec14]{14}, $q_s=O(t\ell_s)$.

Every class has a positive cross witness with 4 active. At any such witness, $H z\ge q_h(1+h_2z)+hbU_2$ since $a>0$. If $hb<0$ then $|b|\le q_h/2$ by $|a|+|b|\le1$. Thus $H\ge0$ and $q_h=O(\delta H)$ there. Recall that all positive cross products are $O(\delta)$ by boundedness of the normals.

\paragraph{Zero-product comparison.}
At $X_h(0)$ increase the signed second coordinate by $p_h'/e$, keeping $z=0$ and $n_1=1$. This makes $S_{5h}=1$, keeps $S_{2h}\ge1$, and gives $S_4\ge1-q_h-O(Qp_h')$. The four-label obstruction and the norm estimate of Section~\hyperref[sec17]{17}, together with $\norm{X_h(0)}\le1-(2+o(1))\ell_h$ from Section~\hyperref[sec14]{14}, imply
\[
 \ell_h=O(q_h+(P+Q)p_h').
\]
Consequently wherever 4 occurs at a negative cross witness, $\ell_h=O((P+Q)p_h')$ by absorption.
\newpage
\paragraph{Classes D and A.}
Let $m>0$ be the product at $\{1,2s,5s\}$. Then $p_s'=O(tm)$ and $U_1=U_2=0$. As 4 is absent,
\[
 q_s=O(t^2 m(P+Q)),\qquad
 0\le Hm\le q_s(1+h_2 m),\qquad H=O(t^2(P+Q)).
\]
For D the opposite incidence of 4, if positive, gives $q_{-s}=O(\delta H)$. If negative, use the zero comparison with $p_{-s}'=O(t\delta)$. Either way $Q=O(t^2\delta(P+Q))$, hence $Q=O(t^2\delta P)$.

\paragraph{Class A and the small transverse derivative.}
Here we need $Q=O(tP)$, including when $P$ is very small. We show $b_0=sb\le O(tP)$, which suffices since $q_{-s}=q_s+2b_0$. Suppose $b_0/(tP)\to+\infty$. Use products $-l,r$ at the specified negative and positive ends. Write $F(z)=Hz-q_s(1+h_2z)$ for $z\ge0$. At $m$, $F(m)<0$. At $r$, $F(r)=aU_1+b_0 U_2>0$ by the absent basis labels. Thus $0<m<r$, $q_s=O(tl)$ by the negative end, and
\[
 -F(m)\le q_s(1-m/r),\quad
 F(r)=O(t(r-m)),\quad mF(r)\le q_s(r-m).
\]
With $\theta=(m+l)/(r+l)$ and $K=(1-\theta)l$, Section~\hyperref[sec8]{8} gives $-F(m),\theta F(r)=O(tK)$ (also $q_s=O(tr)$ by $F(r)>0$). Average the two end normals with weights $1-\theta,\theta$. Their averaged deficits satisfy $\bar U_1=O(tK)$ and $\bar U_2=O(tK+tK/b_0)$ by the end equation and the negative-end bounds.

The average has product $m$. Its image under $G^T$ differs from $X_s(m)$ by
\[
 (2h_1K-\bar U_1)v_1+s(2h_2K-\bar U_2)v_2 .
\]
Its scalar product increment along $X_s(m)/\norm{X_s(m)}$ is $(2+o(1))K$: the second term contributes $O(P(K+tK/b_0))=o(K)$ and $X_s(m)\cdot v_1\to1$. But $\norm{X_s(m)}>1+F(m)\ge1-O(tK)$ while the average has norm at most one. This contradiction proves $b_0\le O(tP)$, and absorbing the $q_s$ error gives $Q=O(tP)$.
\newpage
\paragraph{Class B.}
Here $p_s'=O(t)$ suffices. Thus $q_s=O(t^2(P+Q))$. The positive basis end at $s$ has product asymptotic to $2\delta$ by Section~\hyperref[sec14]{14} and the end equations. Since 4 is absent there, $\delta H=O(q_s)$. The positive appearance of 4 at $-s$ gives $q_{-s}=O(\delta H)$, hence $Q=O(t^2P)$. Moreover $p_{-s}'=O(t\delta)$ by the negative appearance of $-5s$.

\section{Comparing the two orientations}\label{sec19}
In all three classes
\[
 Q=O(tP),\qquad \delta H=O(t^2P),\qquad
 q_h=O(t^2P),\quad p_h'=O(t\delta)
 \quad\text{for at least one common choice of }h.
\]
Use $h=s$ in D and A, $h=-s$ in B. Uniformly for $0\le z\le\delta$ we claim
\[
 \big|\norm{X_j(z)}^2-1\big|=O(tP)\quad(j=\pm1),\qquad
 \big|\norm{X_h(z)}^2-1\big|=O(t\delta P).
\]
For the upper bound, at either positive end $z=r_j\sim2\delta$ we have $U_2=O(t\delta)$. If 1 is active $U_1=0$. Otherwise 4 is active and $aU_1\le Hr_j+|b|U_2=O(t^2P)$ by the preceding estimates. Thus $\norm{X_j(r_j)}^2\le1+O(t\delta P)$ by the fixed-product bound, since $t=o(\delta)$. Use convexity from $z=0$, where the norm is at most one.

For the lower bound, start with the coordinates defining $X_j(z)$. Increase the signed second coordinate by $Y=C_0(p_j'+t\delta)$ at fixed product. A fixed sufficiently large $C_0$ makes $S_{5j}\ge1$ since $e\to1$. Then $S_1=1$, $S_{2j}\ge1$ and $S_4\ge1-O(q_j+QY)$ as $H\ge0$. The norm squared changes by $O(PY)$, so the four-label obstruction yields
\[
 \norm{X_j(z)}^2\ge1-O(q_j+(P+Q)Y).
\]
This proves both estimates, using $t^2=o(t\delta)$ for the chosen orientation.
\newpage
\paragraph{The contradiction.}
Subtract the two squared norms. Exactly,
\[
 \norm{X_+(z)}^2-\norm{X_-(z)}^2
 =4(1+h_2 z)\big((1+h_1 z)A+z C\big)
 \qquad(0\le z\le\delta).
\]
Evaluating at zero and $\delta$ gives $|A|+\delta|C|=O(tP)$. Thus $P=(1+O(t))\beta$ and $|C|=O(t\beta/\delta)=o(\beta)$.

For the chosen orientation, $X_h(z)$ is affine on this interval. The parallelogram identity at $0,\delta/2,\delta$ and the sharper estimate give
\[
 \delta^2\norm{h_1v_1+h h_2 v_2+w}^2
 =2\norm{X_h(0)}^2+2\norm{X_h(\delta)}^2
   -4\norm{X_h(\delta/2)}^2=O(t\delta\beta).
\]
Taking the product of the slope with $v_2$ now gives
\[
 |h_1 A+h h_2\beta+C|
 \le O(\sqrt{t/\delta})\beta=o(\beta).
\]
This is impossible because $h_2\to1$, $A,C=o(\beta)$ and $\beta>0$. This completes the proof of Theorem~\hyperref[thm6]{6}. \hfill$\square$

\paragraph{Reproduction.}
The file \texttt{witness.csv} records one row for each open entry of the Section~\hyperref[sec14]{14} table. The negative apex is given in the original labels after choosing the negative disk and is renamed $-3$ in the proof. The final column identifies the orientation with the sharper error estimate. The primary search and the separate signed-column check verify the incidence data, including the two ends in each orientation. The script \texttt{fixed\_check.py} expands the score and norm identities as integer polynomials. The analytic estimates are proved in the text.

\paragraph{Remaining scope.}
The proof only uses $\beta>0$ at each finite stage and allows $M$ to vanish. It rules out all 50 remaining quadrilateral patterns under the contradiction hypothesis. Sections~\hyperref[sec20]{20}--\hyperref[sec27]{27} handle the rank-one hexagonal branch. Sections~\hyperref[sec28]{28}--\hyperref[sec44]{44} address nonzero limiting axes.

\newpage
\section{Hexagons and the zero-product test}\label{sec20}
\begin{thm}\label{thm7}
In the reduction of Section~\hyperref[sec2]{2} assume $D\to0$, a hexagonal rim and $tR\to0$. Then the limit metric has rank one. The doubled labels limit to distinct vertices and the sole positive diagonal entry is at one of these vertices. Only the 48 pair entries listed in Section~\hyperref[sec23]{23} remain possible.
\end{thm}
The rank assertion follows from Sections~\hyperref[sec3]{3} and \hyperref[sec7]{7}. Use Section~\hyperref[sec10]{10} and sign all three basis vectors to have $d_i>0$. The dominant vertex is 1. Sign repeated labels positively at their respective vertices. For an incident edge use carrier $\{1,-2\}$ and for the opposite edge $\{2,-3\}$, as allowed by the lift data. Put
\[
 L=d_2+d_3-d_1,\qquad r_k=2d_k-L,\qquad k=2,3 .
\]
All three quantities are positive by the rim inequalities. Theorem~\hyperref[thm4]{4} gives $L=o(D)$, so $\max(d_2,d_3)\asymp D$.

\paragraph{A bound with no transverse scale.}
For every $v=(1,\pm1,\pm1)$ the margin identity and projected rim representations imply
\[
 B(v)\le 1-(1-t)|d\cdot v|.
\]
Indeed the center product is at most one plus $t|d\cdot v|$ and every half-length is at least one. Write $j=5-k$ and define $N_k$ by coordinates $1,-1,-1+L/d_k$ in order $1,j,k$. Interpolating the two corners at fixed $1,-1$ gives
\[
 d\cdot N_k=0,\qquad B(N_k)\le 1-(1-t)Lr_k/d_k .
\]
The two endpoint products are $-L,r_k$ and the interpolation weights are $r_k/(2d_k),L/(2d_k)$. This bound retains both small factors.

\paragraph{Choosing the disk.}
For each entry take both global signs as candidates for the negative disk ($z<0$). A label limiting to vertex 1 cannot occur there with $+j$, $j=2,3$. Otherwise $n_1=1+O(|z|)$ by positive weight, $n_j=1+h_j|z|$ and $n_k\ge-1-h_k|z|$, so $z\ge d_1+d_j-d_k-O(D|z|)$, impossible. The same exclusion applies if a positive-weight carrier forces $+j$. The direct signed-label test eliminates one global sign of each of the 206 entries.

\newpage
\section{The 144 same-vertex entries}\label{sec21}
Write $A,J,K$ for the projected vertices $1,-j,-k$. In the remaining negative disk, all neighbors of 4 and 5 belong to these three vertices and the two extras: opposite limiting vertices cannot occur together. Therefore both projected extras lie inside $AJK$. Indeed an interior vertex of the triangulation lies in the interior of the convex hull of its neighbors, so neither extra can be extreme in this five-point hull. For $i=4,5$ write
\[
 p_i=(1-B_i-C_i)e_1-B_i e_j-C_i e_k+\tau_i d,
 \quad B_i,C_i\ge0,\quad B_i+C_i\le1,\quad|\tau_i|\le t .
\]
The letters $B_i$ here denote weights. Both weights tend to zero. At $N_k$ the scores of $1,-j$ equal one and the two extra scores equal $1-C_i L/d_k$. By the four-label obstruction, and interchanging $j,k$ for the second test,
\[
 \max_i C_i>(1-t)r_k,\qquad \max_i B_i>(1-t)r_j.
\]

Choose $j$ with $d_j\ge d_k$. Then $r_j\asymp D$. If extra $i$ occurs in a triangle with $+j$ after possible reversal, then $B_i=O(tD)$ by the weighted deficit estimate, since $-j$ scores at most $-1$ there. This immediately excludes 80 entries with both signs of both axes available for both extras. In the other 64 entries there is just one missing positive incidence, for an extra $E$ and an axis. It must be axis $j$ by the second test. Write $F$ for the other extra. Thus
\[
 B_E\ge cD,\qquad B_F=O(tD).
\]

\paragraph{Using a second representation.}
Put $x=(1-B_E-C_E)e_1-B_E e_j-C_E e_k$. The point $x+3td$ cannot be in the coordinate octahedron. If it were, its convex representation by signed basis points would project to the same center and give axial discrepancy $\tau_E-3t$, contradicting the bound $t$ for every representation in Section~\hyperref[sec2]{2}. Yet its first coordinate is positive and its $j$ coordinate negative eventually. If its $k$ coordinate is nonpositive its one-norm is $1-3tL$. Otherwise its one-norm is $1-2C_E+3t r_k$. We conclude
\[
 C_E<\tfrac32 t r_k.
\]
This reasoning does not require $r_k$ to be comparable to $D$.

\newpage
\paragraph{The remaining triangle tests.}
In projected barycentric coordinates $(B,C)$ the vertices $A,J,K$ are $(0,0),(1,0),(0,1)$. The 64 entries split as follows.
\begin{enumerate}
\item In 16 entries $AEK$ and $AFJ$ are faces. Their interiors cannot overlap, so $B_E C_F\le B_F C_E$ by the angular order at $A$. Thus $C_F=O(t C_E)$.
\item In 16 entries $F$ is surrounded by the three triangles with neighbors $E,J,K$. If its coefficient at $E$ in that triangle is $\mu$, then $1-B_F-C_F=\mu(1-B_E-C_E)$ gives $\mu\to1$. This contradicts $B_F\ge\mu B_E$.
\item In 32 entries $E$ is surrounded by the three triangles with neighbors $F,J,K$. The same argument gives $C_E\ge(1-o(1)) C_F$.
\end{enumerate}
In the first and third cases both $C$ weights are $O(t r_k)$, contradicting the first zero-product test. This finishes the same-vertex exclusion.

\section{The two edge carriers}\label{sec22}
\paragraph{Opposite edge: twelve entries.}
In two entries a negative face contains a label limiting to 1 and a sign of 5, which forces a positive basis label on axis 2 or 3, contrary to Section~\hyperref[sec20]{20}. In the other ten entries the positive disk contains both
\[
 \{1,j,-k\},\qquad \{1,j,i\},
\]
where $i$ is the sign of 5 supported on $\{j,-k\}$. The opposite-edge comparison of Section~\hyperref[sec12]{12} applies with $i$ in place of 5. It uses $D\to0$ and the two indicated faces alone. Thus both remaining scores would decrease strictly with $n_k$, contradicting their maxima at distinct witnesses. The count here includes the eight entries already excluded in Section~\hyperref[sec12]{12}, as we start from the full signed list of Section~\hyperref[sec20]{20}.

\newpage
\paragraph{Incident edge: two entries.}
Here $p_5^*=x e_1-(1-x)e_2$ with $0<x<1$. The negative disk has $\{1,4,-2\}$ and $\{4,5,-3\}$, and the positive disk has $\{1,5,3\}$. Put $\delta=d_3$ and use $y=-z$ so the middle product $m$ is positive. Call the end products $-l,r$ in this variable. Then $l,r>0$ and $l+r=O(\delta)$ by $|d_1-d_2|<\delta$ and the positive-weight rule. The middle also satisfies $m=O(\delta)$ since $n_3$ is bounded.

In a fixed rim representation of 5, the weights at $+3,-3$ are each $O(t\delta)$ by the opposite active ends. It follows that
\[
 p_5=a e_1-b e_2+\tau d,\quad |\tau|=O(t),\quad
 a\to x,\quad b\to1-x .
\]
Indeed $\tau=p_{53}/\delta$. Also $q_0=1-a-b\ge0$ by evaluating at $N_3$, where every projected rim combination scores at most one. At the ends $S_5=1$ and the basis deficits are $O(t|z|)$, so $q_0=O(t\min(l,r))$ by substitution. Consequently Section~\hyperref[sec8]{8}'s interpolation inequalities apply with basis signs $1,-2$ and variable $y$. In particular $0<m<r$. With $N$ the weighted end average there and $K=(1-\theta)l$, we have
\[
 B(n_m)>1-O(tK),\quad
 N_1-(n_m)_1=2K+O(tK),\quad N_2-(n_m)_2=-2K+O(tK).
\]
Write $\Delta=N-n_m$, where $N=(1-\theta)n_-+\theta n_+$ in increasing $y$ order. Equal axial products and $|d_1-d_2|<\delta$ give
\[
 \delta\Delta_3=-d_1\Delta_1-d_2\Delta_2=O((\delta+tD)K).
\]
Match the height exactly by replacing $\theta$ by $\theta'=\theta-\Delta_3/((n_+)_3-(n_-)_3)$. The absolute height gap is at least two by the apex equalities. Since $\theta=(m+l)/(r+l)$,
\[
 K/\theta\le l+r,\quad K/(1-\theta)=l,\qquad
 \frac{|\theta'-\theta|}{\min(\theta,1-\theta)}=O(\delta+tD)=o(1).
\]
Thus the new average $N'$ is convex even when $\delta$ is much smaller than $tD$. The horizontal end separation is $O(\delta)$ by the score deficits, so the correction there is $o(K)$. As the sole positive limiting diagonal is at 1, $G^T n_m=g_1-g_2+o(1)$ has limiting norm one. Taking the scalar product with its unit direction gives
\[
 1\ge B(N')\ge B(n_m)+(2+o(1))K>1,
\]
a contradiction. This argument requires no quantitative bound on $g_3$.

\section{Residual pair configurations}\label{sec23}
This leaves 48 signed entries, proving Theorem~\hyperref[thm7]{7}. \hfill$\square$
Keep $d_i>0$ and $p_4^*=e_1,p_5^*=e_2$. At the two ends with basis signs $1,-2$, record only the two non-apex members. The negative and positive ends have apex signs $-3$ and $+3$, respectively.
\begin{center}
\begin{tabular}{llrr}
Negative & Positive & Fully isolated & Missing isolation\\\hline
$4,-2$ & $1,-5$ &16&0\\
$4,-2$ & $4,-5$ &12&4\\
$4,-5$ & $1,-5$ &12&4
\end{tabular}
\end{center}
All rows also have negative $\{1,4,-2\}$ and positive $\{1,-2,-5\}$. These are necessary conditions only.

\paragraph{A directional test for the next step.}
For $i=4,-5$ put $q_i=1-p_i\cdot N_3$, with $N_3$ now the zero-product normal of Section~\hyperref[sec20]{20}. Both are nonnegative and
\[
 \max(q_4,q_{-5})>(1-t)Lr_3/d_3.
\]
For a member shared at both ends, its opposite third weights are $O(td_3)$ as in Section~\hyperref[sec22]{22}. Resolving it into $a e_1-b e_2+\tau d$ gives $|\tau|=O(t)$ and $q_i=1-a-b$. The two end products are $-L(1+O(D)),r_3(1+O(D))$ by substitution. Thus its deficit is $O(t\min(L,r_3))$, too small to furnish the maximum. This forces the other extra to supply the indicated loss.

More specifically, if 4 is shared, $L=O(td_3)$, and if $-5$ is shared, $r_3=O(td_3)$. Indeed the unshared group is fully isolated in both orientations by Section~\hyperref[sec5]{5}. Section~\hyperref[sec6]{6} bounds the third displacement of its extra by $O(td_3)$. The same resolution therefore has $|\tau|=O(t)$ for the unshared extra, giving deficit $O(t r_3)$ if it occurs at the positive end and $O(t L)$ at the negative end. Compare with the strict maximum bound. In the first row both estimates apply to the respective extras, giving $\min(L,r_3)=O(td_3)$.

In the branch $r_3=O(td_3)$ we also have $d_3=O(t)$. Otherwise take $d_3/t\to\infty$. In Section~\hyperref[sec7]{7} use $s=-1$, so $A=d_1-d_2<0$ and $C=d_1+d_2>0$. The mixed midpoint estimate gives $g_3=d_3(g_1-g_2)+o(d_3)$, whereas the opposite-end subtraction gives $(g_1+g_2)\cdot g_3=-d_3+o(d_3)$. This contradicts $\norm{g_1}^2-\norm{g_2}^2\to1$.

\paragraph{Reproduction and scope.}
The table \texttt{hex.csv} gives both disk choices for each of the 206 rows, indexed by data row of \texttt{chords.csv}. The verifier checks each certificate against the original signed triangles. The next sections treat the residual hexagons and the nonvanishing-axis regime.

\newpage
\section{Eliminating the small positive end}\label{sec24}
\begin{thm}\label{thm8}
Under the hypotheses of Theorem~\hyperref[thm7]{7}, the signs and labels of Section~\hyperref[sec23]{23} necessarily satisfy
\[
 L=O(t\delta),\qquad r_3=(2-O(t))\delta,\qquad \delta=d_3.
\]
Only the first two rows of the table in Section~\hyperref[sec23]{23} remain, comprising 32 entries and eight distinct normalized negative disks.
\end{thm}
\begin{proof}
Suppose along a subsequence that $r_3=O(t\delta)$. Put $E=t\delta$. The mixed chord estimate in Section~\hyperref[sec7]{7} gives $\norm{g_3}^2=O(E+\delta^2)$. We derive the scale of $\delta$ directly below.

\paragraph{Two scalar equations.}
For $s=\pm1$ take the two ends with basis signs $1,2s$ and apex signs $\pm3$. Within this paragraph let $a_\pm$ be their absolute axial products. Write
\[
 w_s=g_1+s g_2,\quad v_s=h_1g_1+s h_2g_2,\quad
 X_\pm=w_s+a_\pm v_s,\quad b_\pm=1+h_3a_\pm.
\]
By Section~\hyperref[sec6]{6} the two images are $X_\pm\pm b_\pm g_3+O(E)$ and have norms $1-O(E)$. Here $a_\pm=O(D)$ and
\[
 a_+-a_-=2s\delta+o(\delta).
\]
For $s=-1$ this follows from $r_3=O(E)$ and $L=2\delta-r_3$ using the mixed end products in Section~\hyperref[sec23]{23}. For $s=1$ use the common positive signs and the difference formula of Section~\hyperref[sec7]{7}.

Subtract the squared norms, retaining the coefficients of both unknown inner products:
\begin{align*}
 O(E)&=(a_+-a_-)\,v_s\cdot(X_++X_-)
 +2(b_+X_++b_-X_-)\cdot g_3\\
 &\qquad +(b_+^2-b_-^2)\norm{g_3}^2 .
\end{align*}
The first term is $4s\delta+o(\delta)$ and the last is $O(\delta(E+\delta^2))=o(\delta)$. Thus for $x_i=g_i\cdot g_3$,
\[
 (1+O(D))x_1+s(1+O(D))x_2=-s\delta+o(\delta).
\]
The limiting coefficient matrix is invertible. Hence $x_1=o(\delta)$ and $x_2=-\delta+o(\delta)$. Solving jointly avoids discarding an $O(D)\norm{g_3}$ error that could exceed $\delta$.

\newpage
\paragraph{Returning to the original centers.}
Set $\lambda=(g_2\cdot g_1)/\norm{g_1}^2=o(1)$,
$v=g_2-\lambda g_1$ and $b=\norm v$. Since $v\cdot g_3=-\delta+o(\delta)$,
\[
 \delta^2=O(b^2(t\delta+\delta^2)),\quad \delta=O(tb^2),\quad
 \frac{\norm{g_3}}{b}=O(t).
\]
Indeed $b=o(1)$ allows absorption of the $b^2\delta^2$ term, and then $t\delta+\delta^2=O(t^2 b^2)$. The physical identities are $g_i\cdot c_j=M\mathbf 1_{i=j}$ and $g_i\cdot u=Md_i$. In particular $M\le R\norm{g_3}$.

Let $P$ project orthogonally onto the span of $g_1,g_2$. The two orthogonal directions $g_1,v$ give
\[
 \norm{Pu}^2=M^2\left(\frac{d_1^2}{\norm{g_1}^2}
             +\frac{(d_2-\lambda d_1)^2}{b^2}\right),
 \qquad \norm{Pu}=O(MD/b)=O(tRD)=o(1).
\]
In three dimensions the perpendicular space is precisely the line of $c_3$. As $u$ is unit, $\norm{(I-P)u}=1-o(1)$. On taking the product with $g_3$ this gives
\[
 (1-o(1))\frac{M}{\norm{c_3}}
 =|g_3\cdot(I-P)u|
 \le M\delta+\norm{g_3}\norm{Pu}
 \le M\big(\delta+O(tD)\big).
\]
Cancel $M>0$. In fact $\delta=O(tb^2)=o(t)$, so $1/R\le1/\norm{c_3}=o(t)$, contradicting $tR\to0$. This excludes the entire third row and the small-$r_3$ alternative in the first row. The minimum bound in Section~\hyperref[sec23]{23} now forces $L=O(t\delta)$, since any failure would give a subsequence with $L/(t\delta)\to\infty$.
\end{proof}

\paragraph{Counting and scope.}
The script \texttt{pair18.py} groups entries by the sorted list of signed negative triangles after normalization. Each row type gives four distinct lists, each occurring four times. The file \texttt{disks18.csv} retains the source row numbers. These counts do not establish realizability. When $L$ is small the two leading right sides in the scalar equations need not have opposite signs, so the transverse lower bound does not follow. We turn to this regime next.

\newpage
\section{A plane for the positive scores}\label{sec25}
\begin{thm}\label{thm9}
In the reduction of Section~\hyperref[sec2]{2}, if $D\to0$, then $\liminf tR>0$.
\end{thm}
Suppose instead that $tR\to0$ on a subsequence. By Theorems~\hyperref[thm6]{6}--\hyperref[thm8]{8} we need only the first two rows of Section~\hyperref[sec23]{23} with $L=O(t\delta)$ and $r_3\sim2\delta$. We use the following notation for their cross witnesses:
\begin{center}
\begin{tabular}{lll}
 & mixed ($s=-1$) & opposite ($s=1$)\\\hline
bottom & $\{4,-2,-3\}$ & $\{1,2,-3\}$\\
top & $\{1,-5,3\}$ or $\{4,-5,3\}$ & one from each group and $3$
\end{tabular}
\end{center}
The mixed middle $\{1,-2,-5\}$ has positive product $m$. The mixed bottom and top products are $-l,r$ with $l\sim L$, $r\sim2\delta$. The opposite products are positive. In the first row of Section~\hyperref[sec23]{23} there is an opposite cross witness with 4. Group two is fully isolated throughout. These facts are tabulated in \texttt{incidence19.csv} or follow from Sections~\hyperref[sec5]{5}, \hyperref[sec6]{6} and \hyperref[sec23]{23}.

\paragraph{The plane.}
Extend $n_1=1+h_1z$ linearly even to negative $z$. On this plane, with $k=n_3$,
\[
 G^Tn=x+n_2v+kw,\quad
 x=\frac{g_1}{1-h_1d_1},\quad v=g_2+h_1d_2x,\quad w=g_3+h_1\delta x .
\]
Off the plane add $(n_1-1-h_1z)x$. Put
\[
 \beta=\norm v^2,\quad \gamma=\norm w^2,\qquad
 P=\beta+\gamma+|x\cdot v|+|x\cdot w|.
\]
Thus $0<P=o(1)$, $\norm x\to1$. On bounded sets in the plane a change of size $Y$ in $(n_2,k)$ changes the squared norm by $O(PY)$.

Imposing also $n_2=s(1+h_2z)$ gives
\[
 B_s=1-h_1d_1-s h_2d_2,\quad z_s(k)=(d_1+s d_2+\delta k)/B_s,
\]
\[
 X_s(k)=x+s(1+h_2z_s(k))v+kw,\qquad
 W_s=X_s'(k)=w+s h_2\delta v/B_s .
\]
We will bound the curvature $2\norm{W_-}^2$ on the mixed line, then separate its two terms using the opposite line.

\newpage
\section{Controlling the first score}\label{sec26}
Write $p_4=a e_1-b e_2+\tau d$, $a\to1$, $b=o(1)$, $|\tau|=O(t)$ by Section~\hyperref[sec23]{23}. Put $q=1-a-b$ and $J=a h_1+b h_2+\tau-h_4$. Then $0\le q=O(tL)$ by the mixed bottom. At positive products, with $U_1=1-S_1$, $U_2=1-S_{2s}$,
\[
 S_4-1=-q+Jz-(1+s)b(1+h_2z)-aU_1+s b U_2 .
\]
At the mixed middle $Jm<q$. Also $L=O(tm)$: the zero-product test in Section~\hyperref[sec23]{23} forces $q_{-5}\gtrsim L$ because $q=O(tL)$. Resolving $p_{-5}$ as there and using both active basis scores at $m$ gives $q_{-5}=O(tm)$ (the coefficient of $m$ is $-q_{-5}+O(t)$).

\paragraph{Lower bounds on $b,J$.}
We claim $b\ge-O(q)$ and $J\ge-O(q)$. At the opposite bottom with product $Z$, $-q+JZ-2b(1+h_2Z)<0$. In the separate case take an opposite cross witness with 4, of product $Z'>Z$. Indeed Section~\hyperref[sec6]{6} gives increasing height from the bottom and $|\Delta n_1|+|\Delta n_2|=O(\delta)|\Delta k|$ there, so $\Delta z=(1+O(D))\delta\Delta k$. At this witness
\[
 -q+JZ'-2b(1+h_2Z')=aU_1-bU_2 .
\]
If $b\ge0$, moving $bU_2$ to the left shows $J\ge0$ since $U_2=o(1)$. If $b<0$ the affine left side increases between the witnesses, so $J>2b h_2$ and the bottom inequality gives $2|b|<q$.

In the shared case the mixed top gives $Jr=q+aU_1+bU_2$, with $U_2=O(tr)$. Thus $J\ge0$ for $b\ge0$, and otherwise $J\ge-O(t|b|)$. The opposite bottom inequality then implies $|b|=O(q)$ for negative $b$. This also covers missing isolation.

\paragraph{Consequences.}
At any positive end, $U_1=0$ or 4 is active. For the mixed top $aU_1=Jr-q-bU_2$ if 4 is active. For the opposite top the $b$ contribution is $-b(2+2h_2 z-U_2)$. Consequently
\[
 U_1=O(q+qz/m)
\]
at either top. At the mixed middle the four-label obstruction gives $B> S_4\ge1-O(q)$.
\newpage
\section{The mixed chord}\label{sec27}
Write $f_s(k)=\norm{X_s(k)}^2$ and let $k_b,k_t$ be the actual mixed bottom and top heights, tending to $-1,1$. We have, for some fixed $c>0$,
\[
 f_-(k_b)\le1-cL,\qquad
 f_-(k_t)\le1+O(Pt\delta+q+q\delta/m).
\]
Indeed, at the bottom $U_1=O(tl)$ by positive weight. The off-plane coefficient is $2h_1l-U_1$, while $n_2$ differs from the line value by $O(l)$ since $z_-(k_b)=O(l)$ by substitution. As $X_-(k_b)\cdot x\to1$, the actual squared norm exceeds the line value by $(4+o(1))l$ and is at most one. At any positive end $z-z_s(k)=-(d_1U_1+s d_2U_2)/B_s$, so the squared norm error is $O(U_1+P U_2)$, giving the top estimate by Section~\hyperref[sec26]{26} and $U_2=O(t\delta)$.

\paragraph{Two lower tests.}
At the middle $k_m$ we have $f_-(k_m)\ge1-O(q)$. Also
\[
 f_-(0)\ge 1-O(q+Pt\delta).
\]
Indeed $z_-(0)\sim\delta$. On the line at zero height, $S_{-5}=1+O(t\delta)$ by the resolution in Section~\hyperref[sec23]{23}, since $q_{-5}=O(tm)$ and $m=O(\delta)$. Decrease $n_2$ by $C t\delta$ on the plane keeping $k=0$. The product changes by $O(Dt\delta)$ and stays positive. Both $S_{-2}$ and $S_{-5}$ increase with derivative $1+o(1)$ in this displacement, so both reach at least one for large fixed $C$. Now $U_1=0$, $U_2\le0$ and $S_4\ge1-O(q)$ by Section~\hyperref[sec26]{26}. Apply the four-label obstruction and the plane norm estimate.

\paragraph{Removing the small denominator.}
If $m<\delta/2$, then $k_m$ lies between the end heights with interpolation weight $\theta=(k_m-k_b)/(k_t-k_b)=O(m/\delta)$ bounded away from one. This follows from $z_-(k_m)=m$, $z_-(k_b)=-l+O(Dl)$ and $L=O(tm)$. Convexity at $k_m$ gives
\[
 c(1-\theta)L\le O(q+Ptm),
\]
so $L=O(Ptm)$ by absorption. If $m\ge\delta/2$, use zero height instead, with weights tending to halves and $q\delta/m=O(q)$, obtaining the same conclusion.

\newpage
Hence $q=O(Pt^2m)$ and the mixed top error is $O(Pt\delta)$. For any affine vector function $X$ of slope $W$, interpolation of squared norms at weight $\theta$ exceeds the squared norm at the interpolated point by $\theta(1-\theta)(k_t-k_b)^2\norm W^2$. At zero height the mixed bounds therefore give
\[
 f_-(k_b), f_-(k_t)=1+O(Pt\delta),\qquad
 \norm{W_-}^2=O(Pt\delta),\quad \gamma=O(P(t\delta+\delta^2)).
\]

\paragraph{Opposite ends.}
For each actual opposite end height $k$,
\[
 f_+(k)=1+O(P(t\delta+t^2D)).
\]
The upper bound follows from $U_1=O(q+qD/m)=O(Pt^2D)$ and $U_2=O(t\delta)$. For the lower bound start at the actual witness, preserve $S_{\pm3}=1$ with its apex sign, set $S_1=1$ and increase $S_2$ to $1+C t\delta$. These three affine score equations for positive product have a coefficient matrix tending to a signed identity. The product stays positive: its numerator $d_1 S_1+d_2 S_2\pm\delta$ is positive and the denominator tends to one. The change in $n$ is $O(U_1+(1+C)t\delta)$. At the witness $S_5=1-O(t\delta)$ by Section~\hyperref[sec6]{6}. In these score coordinates its derivative in $S_2$ tends to one and the other derivatives are bounded. As $U_1=O(t\delta)$ also by Section~\hyperref[sec6]{6}, a fixed large $C$ ensures $S_5\ge1$. The new normal is on the plane, so the four-label obstruction gives the lower bound after comparing to $X_+(k)$: the two plane coordinates differ by $O(t\delta)$.

\paragraph{Separating the two directions.}
Put $\epsilon=t\delta+t^2D+\delta^2$. For both signs $\norm{W_s}^2=O(P\epsilon)$. Since the actual end heights tend to $-1,1$, interpolation of the quadratic $f_s$ after removing its quadratic term gives
\[
 f_s(0)=1+O(P\epsilon),\qquad X_s(0)\cdot W_s=O(P\epsilon).
\]
Subtracting the two values at zero gives $x\cdot v=O(P\epsilon+D\beta)$, because the coefficients of $v$ are $1+O(D)$ and $-1+O(D)$. Either slope equation gives $x\cdot w=o(P)$ by $\gamma=o(P)$ and Cauchy--Schwarz. Thus $\beta\sim P$.

\newpage
More precisely write $a_s=s(1+h_2z_s(0))$, $b_s=s h_2\delta/B_s$. Subtract the slope equations:
\[
 (a_+-a_-)\,v\cdot w+(b_+-b_-)\,x\cdot v
 +(a_+b_+-a_-b_-)\beta=O(P\epsilon).
\]
Here $a_+-a_-\to2$, $b_+-b_-=O(\delta)$ and $a_+b_+-a_-b_-=O(D\delta)$. If $\delta/t\to\infty$ on a subsequence, then $\epsilon=o(\delta)$, so $v\cdot w=o(P\delta)$. But
\[
 v\cdot W_-=v\cdot w-(h_2\delta/B_-)\beta,\qquad
 |v\cdot W_-|\le O(P\sqrt{t\delta})=o(P\delta),
\]
a contradiction. Hence $\delta=O(t)$ and $\norm w=O(t\norm v)$.

\paragraph{Physical radius.}
Let $\Pi$ project onto the span of $x,v$, which is the span of $g_1,g_2$. Since $x\cdot v=o(P)$ and $\beta\sim P$, the unit directions become orthogonal. We have
\[
 x\cdot u=\frac{Md_1}{1-h_1d_1},\quad
 v\cdot u=\frac{Md_2}{1-h_1d_1},\quad
 w\cdot u=\frac{M\delta}{1-h_1d_1},\quad w\cdot c_3=M .
\]
Thus $M\le R\norm w$ and $\norm{\Pi u}=O(MD/\norm v)=O(tRD)=o(1)$. The perpendicular line is spanned by $c_3$. As in Section~\hyperref[sec24]{24},
\[
 (1-o(1))M/\norm{c_3}
 \le |w\cdot u|+\norm w\,\norm{\Pi u}=O(Mt).
\]
This contradicts $tR\to0$ and proves Theorem~\hyperref[thm9]{9}. \hfill$\square$

\paragraph{Scope and checks.}
The remaining issue for the unrestricted exponent is a transformed axis bounded away from zero after extraction. The script \texttt{plane19.py} verifies the signed incidences on all eight disks and checks the plane and interpolation identities on 1,250 rational instances. These checks do not test the asymptotic estimates or certify geometric realizability.

\newpage
\section{A nonvanishing axis must reach a triangle equality}\label{sec28}
\begin{thm}\label{thm10}
In the reduction of Section~\hyperref[sec2]{2} let $D$ tend to a positive limit. Sign the three basis axes so that the limiting components of $d$ are nonnegative. In decreasing order these components are
\[
 (A,B,C),\qquad A=B+C,\qquad 0<A\le\tfrac12 .
\]
The limiting metric has rank at most two. If $C>0$, the margin tends to zero. These conclusions do not require $tR\to0$.
\end{thm}
We retain the carrier labels of Section~\hyperref[sec3]{3} until the final permutation. Write $a_i$ for the limiting signed axis components, $y_i$ for the limiting rows $g_i$ and
\[
 K=G_*\mathbb B+[-1,1]a,\qquad
 h(n)=\Big\|\sum n_i y_i\Big\|+|n\cdot a|.
\]
By Section~\hyperref[sec2]{2}, $K$ is contained in the coordinate octahedron, so $h(n)\le\norm n_\infty$ and $\sum |a_i|\le1$. Section~\hyperref[sec3]{3} gives equality at every cube corner.

\paragraph{Equality along an edge of the cube.}
Fix two coordinates to signs and let coordinate $k$ range over $[-1,1]$. If four distinct labels have limiting center product one throughout this edge, then $h=1$ there. Otherwise they would all qualify together at a fixed normal for large stages. The same holds for three such labels if their triple cannot qualify by augmented nullity. Put $p=\sum_{i\ne k} n_i a_i$ and $Y=\sum_{i\ne k} n_i y_i$. Then
\[
 \norm{Y+s y_k}+|p+s a_k|=1\quad(-1\le s\le1).
\]
Both summands are convex and therefore affine on this interval. In particular
\[
 |a_k|\le |p|,\qquad \norm{y_k}=|a_k|.
\]
Indeed if $a_k=0$ the squared norm is constant. Otherwise $|p|<1$ by the one-norm bound, and squaring the affine norm gives
\[
 Y=(1-|p|)e,\qquad y_k=-\operatorname{sgn}(p)a_k e
\]
for some unit $e$. Thus in either case the three rows are dependent. If $a_k\ne0$, take a limit of the unit axes and margins, possible since $G$ is bounded and $D$ stays positive. Taking products with the limiting unit axis gives $e\cdot u_*=-\operatorname{sgn}(p)M_*$ and $(1-|p|)e\cdot u_*=pM_*$. Hence $M_*=0$.

\newpage
\paragraph{Four rim vertices.}
The doubled carriers are supported on the rim axes by Section~\hyperref[sec2]{2}. Take these to be 1 and 2. Since axis 3 projects inside the diamond, $|d_3|>|d_1|+|d_2|$. In all three possible carrier types there is an equality edge with $n_1=1,n_2=\pm1$ and free coordinate 3: use $1,4$, the signed 2 and the corresponding sign of 5. For the incident carrier choose the sign of 2 in its support. The edge inequality therefore forces $|a_3|=|a_1|+|a_2|$. For the same and pair types both signs work, forcing one of $a_1,a_2$ to vanish. In every quadrilateral case $a_3\ne0$ and $M\to0$.

\paragraph{Six rim vertices and the choice of signs.}
Sign all basis centers to have positive components of $d$ at each stage. The strict triangle inequalities hold before passage to the limit. We justify the disk sign test without assuming bounded score-one normals. At a lifted witness of Section~\hyperref[sec5]{5} use
\[
 \widehat n=n/(1+|z|),\quad \zeta=d\cdot\widehat n,\quad
 \widehat S_i=p_i\cdot\widehat n-(h_{|i|}-1)|\zeta|.
\]
Then $|\zeta|<1$, $\max_i\widehat S_i=1$, and $|\widehat n_i|\le1+t|\zeta|$. Every vertex of the limiting carrier of an active label has signed coordinate $1+O(t|\zeta|)$ by the weighted deficit inequality divided by $1+|z|$. If two positive axes $i,j$ occur in the carrier union of a negative witness, then
\[
 -|\zeta|\ge d_i+d_j-d_k-O(tD|\zeta|),
\]
impossible for bounded $D$. This argument permits $|\zeta|\to1$.

For the same and pair types both edges $n_1=1,n_2=\pm1$ have equality. For the incident type the signed carrier of 5 is $\{1,-2\}$ up to reversal by the lift test below. In each case the edge with $n_2=-1$ gives $a_3\le|a_1-a_2|$. The weak triangle inequalities force equality, proving the assertion for these types.

\paragraph{Lift counts.}
The counts below precede the rank restrictions of Sections~\hyperref[sec4]{4} and \hyperref[sec10]{10}. For a quadrilateral keep the global reversal convention of Section~\hyperref[sec4]{4}. For a hexagon test both signs and retain the negative disks passing the carrier test just proved.
\begin{center}
\begin{tabular}{lrrrr}
Rim & Same & Pair & Incident & Opposite\\\hline
Four &78&188&8&0\\
Six &144&172&8&10
\end{tabular}
\end{center}
\newpage
\section{Joint qualification on the opposite edge}\label{sec29}
In the ten opposite entries the carrier of 5 can be signed $\{2,-3\}$. Let $I$ denote the selected columns. For $j=2,3$ put $k=5-j$ and let $i_j$ be the sign of 5 with carrier $\{j,-k\}$. Define
\[
 J=\{j:\text{adjoining }\{1,4,j\}\text{ to }I
                  \text{ raises nullity}\},\qquad
 T_j=\{1,-k,i_j\}.
\]
Here nullity is over the binary field. The finite test gives
\begin{center}
\begin{tabular}{crr}
$J$ & Entries & Nullity after adjoining all $T_j$, $j\in J$\\\hline
$\{2\}$ &4&2\\
$\{3\}$ &4&2\\
$\{2,3\}$ &2&2
\end{tabular}
\end{center}
The joint test matters in the last row. In data rows 602 and 606 of \texttt{axis20.csv}, either $T_j$ alone preserves nullity one, while adjoining both yields nullity two. To verify this, count subsets of $I$ with each binary boundary. Neither new boundary occurs alone among those sums, but their sum does. In the other eight entries the single new boundary occurs twice. The empty subset is counted throughout. The computation in \texttt{audit28.py} checks these multiplicities and the signed carriers.

For every $j\in J$ the forbidden triple yields equality on $n_1=n_j=1$ with coordinate $k$ free. This proves the rank and margin assertions of Theorem~\hyperref[thm10]{10} in these cases.

Suppose now all three limiting triangle inequalities are strict. For each $j\in J$ consider the corner $n_1=n_j=1,n_k=-1$. Its product $a_1+a_j-a_k$ is positive and strictly below one. The support of the ball image is positive by the corner equality. Thus $K$ has a unique supporting point there, say $q$. Since $h$ equals one throughout the incident edge, $q_k=0$: indeed a supporting point at the midpoint supports at both ends by equality in the average, and is $q$ by uniqueness. Also $q\ne e_1$. Otherwise $e_1-2a$ belongs to $K$ by reversing the positive segment endpoint. Its product with $(1,-1,-1)$ is $1+2(a_2+a_3-a_1)>1$, impossible.

The limiting triangle of $T_j$ lies in this corner plane. Its intersection with $x_k=0$ consists solely of $e_1$, since the other two vertices have strictly negative $k$ coordinate. Hence the triangle misses $K$. Strict separation persists for the moving triangle and $G\mathbb B+[-(1+t),1+t]d$, so $T_j$ qualifies for all large stages. Adjoining these triangles simultaneously contradicts the table and Section~\hyperref[sec2]{2}. This completes Theorem~\hyperref[thm10]{10}. \hfill$\square$

\newpage
\section{Metric data on the boundary}\label{sec30}
Order and sign the axes as in Theorem~\hyperref[thm10]{10}. Put $b=(1-A,-B,-C)$. At each cube corner $v$, the relation $A=B+C$ gives
\[
 v^TH^*v=(1-|v\cdot a|)^2=(v\cdot b)^2 .
\]
Indeed take $v_1=1$ by reversal, so $v\cdot a\ge0$. Averaging with weights $1$ and $v_iv_j$ gives
\[
 H^*=bb^T+\operatorname{diag}(\eta_1,\eta_2,\eta_3),
 \qquad\sum_i\eta_i=0 .
\]
If an equality edge has free coordinate $k$ with $0<a_k<A$, then $\eta_k=0$ and the other rows have projections on the direction of $y_k$ of absolute values $|b_i|$ by the off-diagonal identities. Their squared norms are at least $b_i^2$, so both remaining errors vanish. Thus $H^*=bb^T$ in this subcase. If $a_k=0$, the row $y_k$ vanishes and only a two-dimensional block remains. When the free coordinate is the largest, its diagonal error is $A^2-(1-A)^2=2A-1$. These are necessary constraints only.

\paragraph{Normalization and remaining cases.}
The smallest limiting value of $1-|v\cdot a|$ is $1-2A$. For $A<1/2$ the score-one normals are bounded, since $|z|\le\norm d_1(1+(1+t)|z|)$, where $\norm d_1$ denotes the one-norm of $d$. At $A=1/2$ a corner denominator vanishes and the bounded coordinates of Section~\hyperref[sec28]{28} still apply. Sections~\hyperref[sec31]{31}--\hyperref[sec35]{35} handle the first range, and Sections~\hyperref[sec36]{36}--\hyperref[sec44]{44} handle the endpoint.

\paragraph{Reproduction.}
The script \texttt{axis20.py} starts from the carrier cycles, reuses the rim lift enumeration and applies the normalized sign test. The file \texttt{axis20.csv} lists the selected zero-based columns and lift, the forbidden indices and the columns adjoined jointly. For hexagons the multipliers on the original axes are $(1,a,b)$ in the file notation. The opposite carrier uses multiplier $a$ on label 5. The joint nullities are checked by set-based elimination and by bit columns. The rational grid verifies the corner square formula only.

\newpage
\section{Below the singular value of the axis sum}\label{sec31}
\begin{thm}\label{thm11}
In Theorem~\hyperref[thm10]{10}, suppose $0<A<1/2$. Then the ordered absolute components are $(A,A,0)$. For a hexagon only the distinct pair type survives, with $a_1=a_2=A$ and $a_3=0$ in positive rim signs.
\end{thm}
Here $a$ denotes the limiting axis in the carrier order, before sorting. All unmarked witness coordinates are in the score-one normalization. Since $\sum|a_i|=2A<1$, these coordinates are uniformly bounded. We also use the hatted coordinates of Section~\hyperref[sec28]{28}. The two normalizations are related by
\[
 n=\widehat n/(1-|\zeta|),\qquad z=\zeta/(1-|\zeta|).
\]
All inverse denominators stay bounded away from zero. Neither $tR\to0$ nor a rate of convergence of $d$ is assumed.

\paragraph{First reductions.}
For four rim vertices the same and pair cases already have a zero component by Section~\hyperref[sec28]{28}. In the incident case suppose all components are nonzero. Sign the carrier as $\{1,2\}$ and choose $d_3>0$ by reflection of the axis, signing the third basis center if needed. Equality on the edge with $n_1=n_2=1$ implies $|a_1+a_2|=a_3=|a_1|+|a_2|$. We can take $a_1,a_2>0$ by the choices of axis and third label. Then $\norm{y_3}=A$. In six of the eight entries an additional forbidden triple $\{1,4,\pm3\}$ yields an equality edge with free coordinate 2. Section~\hyperref[sec30]{30} gives $H^*=bb^T$ in sorted order, forcing $\norm{y_3}=1-A$, impossible. The two remaining entries are treated below.

For a hexagon use positive rim signs. In the same-vertex case use only the two zero-product tests of Section~\hyperref[sec21]{21}. Section~\hyperref[sec28]{28} places all neighbors of the positive extras in $\{1,-2,-3,4,5\}$ on the negative disk. The two barycentric weights of each extra away from vertex 1 tend to zero since the representation error is at most $tD$. The corner bound $B(v)\le1-(1-t)|d\cdot v|$ follows from the rim representation even for nonvanishing $D$. The same two tests apply without bounding the original witnesses. Consequently $r_2,r_3\to0$, giving $a_1=0$, $a_2=a_3=A$. Both edges with $n_1=1,n_2=\pm1$ give $y_1=0$ and $\norm{y_2}=1-A$ by the affine equalities of Section~\hyperref[sec28]{28}. But the edge with $n_1=n_3=1$ gives $\norm{y_2}=A$, impossible.

\paragraph{Monotone scores.}
All ten opposite entries contain the two positive triangles in Section~\hyperref[sec22]{22}. In hatted coordinates with $\widehat S_1=\widehat S_j=1$, the first and $j$ coordinates are $1+(h_i-1)\zeta$ for the respective indices. For the remaining coordinate $k$,
\[
 [1-d_1(h_1-1)-d_j(h_j-1)]\Delta\zeta=d_k\Delta\widehat n_k .
\]
The bracket tends to one. The two score slopes in $\widehat n_k$ tend to $-1$ and the strictly negative $k$ coefficient of the signed extra. Both scores therefore decrease strictly, which is impossible. In four incident hexagons the positive triangles $\{1,3,-2\},\{1,3,5\}$ give the same test, since 5 has carrier $\{1,-2\}$.

\newpage
\section{Interpolation for the incident carrier}\label{sec32}
Put $s=1$ for the two remaining quadrilaterals and $s=-1$ for the four remaining hexagons. The carrier of 5 is $\{1,2s\}$. For a hexagon $a_3\le|a_1-a_2|$ by Section~\hyperref[sec28]{28}, with equality by the triangle inequalities. We now exclude $a_3>0$ in these hexagons and finish the quadrilateral case under its nonzero-component assumption.

There is a middle triangle $\{1,2s,4\}$ and two end triangles with 5 and respective apices $-3,3$ of negative and positive product. For the quadrilateral the sign of an active apex follows also from $d_3>|d_1|+|d_2|$ and the hatted coordinate bounds: an opposite product sign would require $|\zeta|\le O(tD|\zeta|)$. At both ends $U_1=1-S_1$ and $U_2=1-S_{2s}$ are nonnegative and $O(t|z|)$ by positive weights. Write
\[
 p_5=\alpha e_1+s\beta e_2+\tau d .
\]
Here $\alpha,\beta$ have strictly positive limits and $\tau=O(t)$. For a quadrilateral this is the rim representation. For a hexagon the two opposite third weights are $O(t)$ by the active ends and $d_3$ stays positive. Moreover $q=1-\alpha-\beta\ge0$ by testing at $(1,s,-(d_1+s d_2)/d_3)$ of zero product.

Choose the sign of the product variable to put the middle at $m\ge0$ and call the end values $-l,r$. Then $S_5=1+F-\alpha U_1-\beta U_2$ with $F=-q+(\alpha h_1+\beta h_2-h_5)|z|+\tau z$. At the ends $F>0$ by the absent basis member, giving $q=O(t\min(l,r))$ by absorbing the nonpositive term $-q|z|$. At the middle $F<0$. The scalar estimates of Section~\hyperref[sec8]{8} give $m<r$ and, with $\theta=(m+l)/(r+l)$ and $K=(1-\theta)l$,
\[
 B(n_m)>1-O(tK),\quad
 G^T(N-n_m)=2K\left[g_1+s g_2-\frac{d_1+s d_2}{d_3}g_3\right]+O(tK),
\]
where $N$ is the end average at product $m$. Indeed both averaged deficits are $O(tK)$ and the third difference follows from equality of products.

\newpage
To check the supporting direction, let $p=a_1+s a_2$, so $|p|=a_3>0$. Section~\hyperref[sec28]{28} gives
\[
 y_1+s y_2=(1-|p|)e,\qquad y_3=-\operatorname{sgn}(p)a_3e .
\]
The bracket tends to $e$. Also $G^T n_m\to e$: along any convergent subsequence with middle height $k$ and product $z_*$ we have $z_*=p(1+|z_*|)+a_3 k$, $|k|\le1+|z_*|$. Hence $\operatorname{sgn}(p)z_*=|z_*|$, giving the claim by substitution. Thus $B(N)\ge B(n_m)+(2+o(1))K>1$, a contradiction.

\paragraph{Pair disks.}
Among the 172 hexagonal pair entries each orientation and apex sign has at most one end. Indeed in hatted coordinates near such a witness the maximum in each group is its signed basis coordinate plus a function of Lipschitz constant $o(1)$, and the apex has the same property. The three maxima are one. Subtracting shows two witnesses would coincide, violating the four-label obstruction. This removes 124 entries.

Suppose $a_3>0$. By Section~\hyperref[sec28]{28}, $|a_1-a_2|=a_3$. Exchange the two groups if needed to have $a_1=a_2+a_3$. Section~\hyperref[sec28]{28} on the mixed edge gives $\norm{y_3}=a_3$. The off-diagonal identities of Section~\hyperref[sec30]{30} and the trace now give
\[
 (y_1,y_2,y_3)=((1-a_1)e,-a_2 e,-a_3 e)
\]
for a unit $e$, also if $a_2=0$: project onto $-y_3/a_3$ and use the trace to exhaust the squared lengths.

Set $\delta=d_3$ and $L=d_2+\delta-d_1\to0$. Of the 48 entries, 16 in either fixed ordering have mixed bottom $\{4,-5,-3\}$. At this end the hatted basis coordinates are $(1,-1,-1)+O(t|\zeta|)$, so $|\zeta|\sim L$. Both extra deficits at the zero-product normal $N_3$ of Section~\hyperref[sec20]{20} are $o(L)$: the normal differs from the hatted end by $O(L)$, each extra differs from its signed basis point by $o(1)$, and their hatted score differences at the end are $O(tL)$. This contradicts the strict maximum in Section~\hyperref[sec23]{23} since $r_3/\delta\to2$.

\newpage
\section{Two slopes at positive third component}\label{sec33}
The other 32 entries have precisely the witnesses needed in Section~\hyperref[sec25]{25}, as checked in \texttt{cases21.csv}. We give the modified estimates, as the coefficients of the two lines now have different nonzero limits. Use $x,v,w,P,\beta,X_s,W_s,B_s$ from Section~\hyperref[sec25]{25}. Here $x\to e$, $v,w\to0$, and $B_s$ stays positive. Put $f_s(k)=\norm{X_s(k)}^2$.

\paragraph{Controlling the first deficit.}
Use Section~\hyperref[sec26]{26}'s notation $q,b,J$ for 4. The mixed bottom $\{4,-2,-3\}$ gives $q=o(L)$ by the preceding hatted comparison. At the mixed middle $\{1,-2,-5\}$ of positive product $m$ the analogous comparison with $N_3$ gives $q_{-5}=o(m)$, since $d_3$ stays positive and the first two hatted coordinates differ from $(1,-1)$ by $O(tm)$. Thus $L=o(m)$ by Section~\hyperref[sec23]{23} and $Jm<q$.

The bounds $b\ge-O(q)$ and $J\ge-O(q)$ of Section~\hyperref[sec26]{26} still hold. In the separate case the opposite witness with 4 has product strictly above the opposite bottom: in hatted coordinates the group maxima force the first two coordinate differences to be $o(1)$ times the height difference. The negative apex score decreases strictly with height, and the product increases since $a_3>0$. The original positive product is increasing in the hatted product. The remaining inequalities of Section~\hyperref[sec26]{26} use only bounded products, positive weights and the indicated incidences. In particular both top deficits satisfy $U_1=O(q+q/m)$, and $f_-(k_m)>1-O(q)$.

\paragraph{Mixed line.}
At the actual bottom $l=|z|\sim L$. Relative to $X_-(k_b)$ the off-plane coefficient is $2h_1l-U_1$ and the second coordinate error is $O(l)$ since $B_-$ stays positive. Hence for some $c>0$,
\[
 f_-(k_b)\le1-cL,\qquad f_-(k_t)\le1+o(P)+O(q/m).
\]
The top comparison uses $U_2=O(t)$ and the plane estimate. At height zero $z_-(0)$ has a positive limit. Decreasing $n_2$ on the plane by a suitable $o(1)$ makes both second-group scores at least one: their derivatives in this displacement tend to $1+a_2/(1-a_1)$. Both starting scores tend to one. As in Section~\hyperref[sec27]{27}, $S_4\ge1-O(q)$, so $f_-(0)\ge1-O(q)-o(P)$.
\newpage
If $m\to0$, then $k_m$ lies between the end heights with weight $O(m)$ on the top. Indeed $z_-(k_m)=m$, $k_b=-1+O(L)$, $L=o(m)$ and $z_-'$ has a positive limit. Convexity at the middle gives $c(1-o(1))L\le O(q)+o(P)m$. If $m$ stays bounded below use height zero with both weights bounded below instead. In either case $L=o(Pm)$, hence $q/m=o(P)$. Interpolating at zero now gives
\[
 f_-(k_b), f_-(k_t)=1+o(P),\qquad \norm{W_-}^2=o(P).
\]
Thus $f_-(k)=1+o(P)$ uniformly for bounded $k$ by quadratic interpolation.

\paragraph{Opposite ends and slope difference.}
At each opposite end height $k$ we have $f_+(k)=1+o(P)$. The upper estimate uses $U_1=o(P)$ and $U_2=O(t)$. For the lower estimate impose scores one for 1 and the signed apex, and $1+Y$ for 2. The score matrix for positive product has bounded inverse since its determinant in absolute value is at least $1-\sum h_i d_i$ over the three basis indices, bounded away from zero. The numerator of the new product is $d_1+d_2(1+Y)\pm\delta>0$. The score of 5 at the original end tends to one and its derivative in the second score tends to one. Hence some $Y=o(1)$, $Y\ge0$, gives four scores at least one. The new normal lies on the plane within $o(1)$ of the corresponding line point. This gives the lower bound.

Write $u_s(k)=s(1+h_2 z_s(k))$ and $c_s=h_2\delta/B_s$, so $u_s'=s c_s$. At both opposite heights the difference $u_+-u_-$ is bounded away from zero by the identity
\[
 u_+(k)-u_-(k)=2(1+h_2 z_+(k))(1-h_1d_1)/B_- ,
\]
whose factors have positive limits at the opposite ends. Subtract the two squared norms and divide by this difference to obtain
\[
 2x\cdot v+(u_++u_-)\beta+2k\,v\cdot w=o(P).
\]
The two heights differ by at least two. Taking the slope and using $W_-=w-c_-v$ gives
\[
 (c_+-c_-)\beta+2v\cdot w=o(P),\qquad
 (c_++c_-)\beta=o(P).
\]
\newpage
Since both $c_s$ have positive limits, $\beta=o(P)$ and $\norm w^2=o(P)$. The value equation gives $x\cdot v=o(P)$, and $X_-(0)\cdot W_-=o(P)$ by the mixed quadratic estimate gives $x\cdot w=o(P)$. This contradicts the definition of $P$ and proves Theorem~\hyperref[thm11]{11}. \hfill$\square$

\paragraph{Scope.}
Below $A=1/2$ the only remaining axes are permutations and sign changes of $(A,A,0)$. The argument does not give a uniform rate for the vanishing component. At $A=1/2$ the inverse normalization used in this section need not be bounded. Sections~\hyperref[sec34]{34}--\hyperref[sec44]{44} treat both issues.

\paragraph{Checks.}
The script \texttt{stage21.py} reads the 608 rows of \texttt{axis20.csv}. The output uses one-based data row numbers. In the hexagonal pair case the two tests separated by a hyphen correspond to the original and exchanged order, respectively. The check in \texttt{audit28.py} expands each signed label into its carrier vertices, testing for conflicting coordinates and retaining the limiting signs in input disk order. For each of the two pair orders, 16 shared bottoms and 32 plane cases are recovered. The label \texttt{edge} denotes use of the cube edge equalities, and \texttt{second-edge} uses an additional forbidden triple. The rational samples check the slope identity, not the asymptotic proof.

\newpage
\section{The two equal components below the endpoint}\label{sec34}
\begin{thm}\label{thm12}
In the reduction of Section~\hyperref[sec2]{2}, if the limiting one-norm of $d$ is less than one, then $\liminf tR>0$. For a hexagon with nonzero limiting axis in this range, the positive rim labeling of Theorem~\hyperref[thm11]{11} satisfies
\[
 d_3=O(t),\qquad |d_1-d_2|=O(t).
\]
\end{thm}
By Theorems~\hyperref[thm9]{9}--\hyperref[thm11]{11} it remains to treat $(A,A,0)$ up to permutation and signing, with $0<A<1/2$. All score-one witnesses are bounded and all changes between hatted and original coordinates in Section~\hyperref[sec31]{31} have bounded inverse denominators.

\paragraph{Quadrilateral geometry.}
Let $d_3=\delta>0$ be the interior axis. In the same and pair cases use the equality edges of Section~\hyperref[sec28]{28}. In the same case $a_2=0$: if $a_1=0$ instead, the two signs of 2 give $y_1=0$, $\norm{y_2}=1-A$, incompatible with the edge having free coordinate 2. Exchange the groups in the pair case if needed. With $d_1>0$ we have
\[
 a_1=a_3=A,\quad a_2=0,\qquad
 (y_1,y_2,y_3)=((1-A)e,0,-Ae).
\]
Indeed the two edges give the same unit direction from $y_3$. In the incident case sign the carrier $\{1,2\}$ and choose $a_1+a_2=A$ as in Section~\hyperref[sec31]{31}, allowing one summand to vanish.

For $s=\pm1$ put $\ell_s=\delta-d_1-sd_2>0$ and $N_s=(1,s,-(d_1+sd_2)/\delta)$. Use only $s=1$ for the incident type. Then $\ell_s\to0$. Interpolating the corner bound of Section~\hyperref[sec20]{20}, valid here by the diamond representation for the extras and the basis bound for 3, gives
\[
 B(N_s)\le 1-(1-t)\ell_s(2\delta-\ell_s)/\delta.
\]
At a negative cross witness $|\zeta|\le\ell_s+O(t|\zeta|)$ by the hatted first two coordinates and the lower bound on the third. Thus every participating extra has projected loss $O(t\ell_s)$ by its signed rim representation. For the incident case use this whenever both signed basis scores are $1-O(t|z|)$, in particular when 5 is active. Two different participating extras in one orientation contradict the four-label obstruction at $N_s$.

\newpage
\paragraph{Same and incident carriers.}
For the 156 oriented same entries the tests of Sections~\hyperref[sec14]{14}--\hyperref[sec15]{15} apply. The preceding bound supplies the loss test, including the lower bound $\ell_s$ on the other loss. The negative star estimate uses $\nu/\delta=O(t)$ unchanged. For the ordering test, the minimum of the affine bounds for $n_1$ has slopes $1+o(1)$ on the positive side, so the slope of $n_3-h_3z$ on each piece tends to $(1-2A)/A>0$. At both positive ends $z\to 2A/(1-2A)$ by substitution, hence $z/(1+h_2z)\to2A$. The positive star comparison of losses and all switch tests therefore give the same contradictions.

Of 16 oriented incident entries, eight contain both $\{1,2,j\}$ and $\{1,5,j\}$ on the same disk, with $j$ its signed apex. In hatted coordinates at fixed scores of $1,j$ both remaining scores increase strictly with coordinate 2, impossible. Four have negative $\{1,2,4\}$ and $\{4,5,-3\}$, excluded by the loss test. Four have positive $\{1,2,4\}$ between ends $\{1,5,-3\}$ and $\{4,5,3\}$. Section~\hyperref[sec32]{32} applies verbatim since $|a_1+a_2|=a_3>0$ and both limiting weights of 5 are positive.

\paragraph{Distinct pairs.}
Of 376 oriented entries, 240 have repeated ends excluded by the hatted uniqueness argument of Section~\hyperref[sec32]{32}. The loss test removes 86 more. Among the remaining 50, 42 have each extra occurring in both orientations, giving $q_h,p_h'=O(t)$ in Section~\hyperref[sec17]{17} notation by the projected loss estimate at active witnesses (bounded products suffice). These are class D. In four entries only 4 misses an orientation (A), and in four only 5 does (B). Each missing extra occurs at both ends of its available orientation, with a middle triangle containing the two signed basis labels and the other extra.

For clarity, the loss in the missing orientation is also $O(t)$. Write the available signed extra as $\alpha$ times its own signed basis vector plus $\rho$ times the other and an axial term of coefficient $O(t)$. Then $\alpha\to1$, $1-\alpha-\rho=O(t)$, and $2\rho\ge-(1-\alpha-\rho)$. If $\rho/t\to+\infty$, the middle comparison in Section~\hyperref[sec8]{8} applies with the small positive weight $\rho$. The averaged deficits are $O(tK/\rho)=o(K)$. The gain in supporting product is $(2+o(1))K$ as in Section~\hyperref[sec32]{32} since $a_1+s a_2=a_3=A$. Thus $\rho=O(t)$, as required.

\newpage
\paragraph{Fixed product comparison at finite $A$.}
Use Sections~\hyperref[sec17]{17}--\hyperref[sec19]{19} with $v_i=g_i-d_i g_3/\delta$, $w=g_3/\delta$. Here $v_1\to e$, $v_2\to0$, $w\to-e$, so $X_h(z)\to e$ uniformly for bounded positive $z$. To distinguish the scalar products from the axis limit write
\[
 \beta=\norm{v_2}^2,\quad J=v_1\cdot v_2,\quad C=w\cdot v_2,\qquad
 P=\beta+|J|+\delta|C| .
\]
We detail the orders since $\delta$ now has a positive limit. Set $Q=\max q_h$. The test at zero product of Section~\hyperref[sec18]{18} gives $\ell_h=O(q_h+(P+Q)p_h')$. At a negative occurrence of 4 absorb $q_h=O(t\ell_h)$. The positive occurrence of 4 gives $H\ge0$ and $q_h=O(H)$ there. In D and A the positive middle at $s$ gives $p_s'=O(tm)$ and $Hm\le q_s(1+h_2m)$, hence $H=O(t^2(P+Q))$. In B the negative occurrence at $s$ gives $q_s=O(t^2(P+Q))$, and the positive basis end there bounds $H$ by the same order since its product tends to $2A/(1-2A)>0$. In D and B the opposite incidence then gives $Q=O(t^2(P+Q))$. For A the small transverse derivative argument of Section~\hyperref[sec18]{18} gives $sb\le O(tP)$: its proof uses $X_s(m)\cdot v_1\to1$, $X_s(m)\cdot v_2=O(P)$, and bounded products, all valid here. Thus in all cases
\[
 Q=O(tP),\qquad H=O(t^2P).
\]
At the positive ends $U_2=O(t)$ and $U_1=O(t^2P)$ by the active equation. Interpolate from zero and use the lower test of Section~\hyperref[sec19]{19} with $Y=O(t)$ to obtain $\norm{X_h(z)}^2=1+O(tP)$ for $0\le z\le A$ in both orientations. The exact difference identity there gives $|J|+|C|=O(tP)$, hence $P\sim\beta$. The midpoint identity yields
\[
 \norm{h_1v_1+h h_2v_2+w}^2=O(t\beta)
\]
for both signs. Subtracting the vectors contradicts $\beta>0$. This excludes quadrilaterals in the indicated open range.

\newpage
\section{Quantitative hexagon estimates}\label{sec35}
For the 48 pair entries of Section~\hyperref[sec32]{32} use positive rim signs. Now $\delta=d_3\to0$, $d_1,d_2\to A$ and $|d_1-d_2|<\delta$. The two equality edges give $y_3=0$ and
\[
 \norm{y_1-y_2}=1,\qquad \norm{y_1+y_2}=1-2A .
\]
We need the third-coordinate scale even though $D$ stays positive.

\paragraph{Displacements in hatted coordinates.}
Repeat Section~\hyperref[sec6]{6} with $\widehat n$ and $\zeta$. At mixed cross witnesses $|\zeta|=O(\delta)$ by the positive-weight rule and absorption of $O(t|\zeta|)$. For a group missing isolation the extra occurs at both mixed ends, so its third coordinate is $O(t\delta)$: in any fixed rim representation the weights on both signs of 3 are $O(t\delta)$ by the opposite active ends, and the axial term contributes at most $t\delta$. At opposite cross witnesses its basis member is active.

For fully isolated groups put $W$ equal to the largest absolute third displacement. At fixed orientation the hatted score difference is
$\eta w\cdot\widehat n-(h_{\rm extra}-h_i)|\zeta|$ with the notation of Section~\hyperref[sec6]{6}. With $k=\widehat n_3$ and $L'$ the total change of the other two coordinates, the group maxima give
\[
 L'\le o(1)L'+O(W+t\delta)|\Delta k|,\qquad
 |\Delta\zeta|\le O(L'+\delta|\Delta k|).
\]
Here all length corrections in the hatted scores are $O(t)$. The difference of extra and basis scores therefore changes by $\eta w_3\Delta k$ up to $(o(W)+O(t\delta))|\Delta k|$. The apex scores have strict opposite monotonicities. If $W/(t\delta)$ diverged the maximizing group would split consistently between the two ends in both orientations, contrary to the signed orders verified in \texttt{stage22.py}. Thus $W=O(t\delta)$. Both strict signs in each fully isolated group give score differences $O(t\delta)$ throughout. In particular all basis deficits at ends are $O(t\delta)$, both mixed extras are within $O(t\delta)$ of one, and at least one opposite extra is as well. The original end norms are $1-O(t\delta)$ by the four-label obstruction and bounded rescaling.

\paragraph{Choosing the short end.}
Resolve both mixed extras as in Section~\hyperref[sec23]{23} with axial coefficients $O(t)$ by dividing their third coordinates by $\delta$. At either end an active extra has loss $O(t|z|)$ at $N_3$ by the projected score equation. The mixed end products have magnitudes asymptotic to $L=d_2+\delta-d_1$ and $r_3=2\delta-L$ respectively by hatted substitution.

\newpage
The strict maximum bound of Section~\hyperref[sec23]{23} implies $\min(L,r_3)=O(t\delta)$ since both extras occur among the ends. Exchange groups if necessary so $L=O(t\delta)$. The bottom cannot contain both extras, as their losses would then both be $O(tL)$. Hence the witnesses of Section~\hyperref[sec25]{25} apply and the second group is fully isolated.

\paragraph{Plane estimates without a rank assumption.}
Use $x,v,w,P,\beta,X_s,W_s,B_s$ from Section~\hyperref[sec25]{25}. Here $x,v$ are bounded, $w\to0$, $B_-\to1$ and $B_+\to1-2A$. The plane estimate $O(PY)$ remains valid by expansion. Write $f_s(k)=\norm{X_s(k)}^2$ in the original height. We claim
\[
 \norm{W_-}^2=O(Pt\delta),\qquad
 f_-(k)=1+O(Pt\delta)\quad\text{for bounded }k,
\]
and at both opposite heights
\[
 f_+(k)=1+O(P(t\delta+t^2)),\qquad f_+(k)=1+O(t\delta).
\]

Here are the details of the changes to Sections~\hyperref[sec26]{26}--\hyperref[sec27]{27}. The loss $q$ of 4 is $O(tL)$ and $L=O(tm)$ from the middle equation for 5. For the opposite product ordering in Section~\hyperref[sec26]{26} the hatted bound on $L'$ gives $\Delta\zeta=(1+O(t))\delta\Delta k$ in hatted height. Thus $b,J\ge-O(q)$ and $U_1=O(q+qz/m)$ at the tops as there. At the mixed bottom the exact identity of Section~\hyperref[sec47]{47} gives $z_-(k_b)=-l+O((t+\delta)l)$ by inserting $U_1=O(tl)$ and $d_1h_1-d_2h_2=O(\delta+t)$ into the line equation. Consequently the actual image exceeds the line vector by
\[
 2l(x-v)+o(l),\qquad x-v\to y_1-y_2,\quad
 X_-(k_b)\to y_1-y_2 .
\]
This gives $f_-(k_b)\le1-cL$. At zero height $z_-(0)\sim\delta$, so the $O(t\delta)$ displacement on the plane keeps the product positive and raises the two second-group scores with derivatives tending to $1/(1-A)$. All other mixed interpolation estimates of Section~\hyperref[sec27]{27} apply, giving $L=O(Ptm)$, $q=O(Pt^2m)$ and the mixed claim by the quadratic identity.
\newpage
At the opposite ends $U_1=O(Pt^2)$ by the top estimate or zero at the bottom, and $U_2=O(t\delta)$. For the lower bound use the three score coordinates of Section~\hyperref[sec27]{27}: their determinant stays bounded away from zero since $2A<1$. The score of 5 is $1-O(t\delta)$ by full isolation, and $U_1$ is also $O(t\delta)$ by the hatted estimates. Increasing the second score by a sufficiently large multiple of $t\delta$ after restoring the first and apex scores gives the lower bound $1-O(Pt\delta)$. Direct comparison with the actual end norms gives the second opposite estimate.

\paragraph{Bounding $\delta$.}
Set $u_s(k)=s(1+h_2z_s(k))$ and $c_s=h_2\delta/B_s$. At the two opposite heights $u_+-u_-$ stays bounded below by Section~\hyperref[sec33]{33}'s identity. Dividing the difference of the two squared norms by this factor gives
\[
 2x\cdot v+(u_++u_-)\beta+2k\,v\cdot w=O(P(t\delta+t^2)).
\]
The heights are separated by at least two. The slope of the left side is
\[
 (c_++c_-)\beta+2v\cdot W_- .
\]
We first show $P=O(\beta)$. Indeed $w=W_-+c_-v$ gives $\norm w^2=O(Pt\delta+\delta^2\beta)$. The value equation gives $|x\cdot v|=O(\beta)+o(P)$ by Cauchy--Schwarz. The mixed polynomial gives $X_-(0)\cdot W_-=O(Pt\delta)$, so $|x\cdot w|=O(\beta)+o(P)$ by the same decomposition. Absorption proves the assertion. Thus the slope estimate yields
\[
 \delta\le O(t\delta+t^2+\sqrt{t\delta}),
 \qquad \delta=O(t),\qquad \norm w=O(t\norm v).
\]
In particular the rate holds before any assumption on $tR$.

\paragraph{The angle that can collapse.}
Let $b_\perp$ denote the length of the component of $v$ perpendicular to $x$. We need $\norm w=O(tb_\perp)$. This follows immediately if $b_\perp$ is comparable to $\norm v$. Otherwise extract a subsequence with $b_\perp=o(\norm v)$. Since $P=O(\beta)$ and $\norm x$ stays positive, $|x\cdot v|=O(\beta)$ now forces $\norm v$ bounded below. The vectors $X_-(0),X_+(0)$ have limiting norms one by the estimates above and their limiting directions are collinear with $v$.

\newpage
Both $W_s$ have squared norm $O(t\delta)$ since $\delta=O(t)$. Using the unweighted $O(t\delta)$ estimates at both ends of each line and subtracting the quadratic term gives $X_s(0)\cdot W_s=O(t\delta)$. The relation between the two vectors at zero height is
\[
 X_+(0)=\lambda X_-(0)+O(b_\perp),\qquad |\lambda|=O(1).
\]
Indeed choose $\lambda$ to match projections onto $x$, whose denominator stays away from zero. Subtracting the slope products and using $W_+-W_-=(c_++c_-)v$ gives
\[
 (c_++c_-)|X_+(0)\cdot v|
 \le O(t\delta+b_\perp\sqrt{t\delta}).
\]
The inner product is bounded away from zero. Hence $\delta=O(tb_\perp^2)$, and $\norm w\le O(\sqrt{t\delta}+\delta)=O(tb_\perp)$ as required.

\paragraph{Radius.}
If $tR\to0$ on a subsequence, project onto $\operatorname{span}(x,v)$ using $x$ and the orthogonal component of $v$. The identities of Section~\hyperref[sec27]{27} give
\[
 \norm{\Pi u}=O(M/b_\perp)\le O(R\norm w/b_\perp)=o(1).
\]
The perpendicular space is the line of $c_3$, so
\[
 (1-o(1))M/\norm{c_3}\le |w\cdot u|+\norm w\,\norm{\Pi u}
 =O(M\delta+Mt)=O(Mt).
\]
This contradicts $tR\to0$ and proves Theorem~\hyperref[thm12]{12}. \hfill$\square$

\paragraph{Scope and replay.}
A remaining counterexample sequence must have $\norm d_1\to1$ after extraction, with sorted limiting absolute components $(1/2,B,C)$ and $B+C=1/2$. Here $\norm d_1$ denotes the one-norm. The estimate above is not uniform as $A$ approaches $1/2$. The script \texttt{stage22.py} checks the 48 hexagon entries in both orders and the quadrilateral orientations, linking same-vertex entries to the earlier star and order checks. The file \texttt{cases22.csv} uses one-based data rows in \texttt{axis20.csv}. Its sign multiplies the lift before the hexagonal axis signing or the quadrilateral apex renaming. The rational tests verify the divided difference and slope identities only.

\newpage
\section{The singular boundary}\label{sec36}
\begin{thm}\label{thm13}
If the limiting one-norm of $d$ is one, the sorted absolute components are $(1/2,1/2,0)$. The following possibilities remain in the carrier order of Section~\hyperref[sec3]{3}, using absolute values:
\begin{center}
\begin{tabular}{lll}
Rim & Doubled carriers & Limiting components\\\hline
Four or six & both at vertex 1 & $(0,1/2,1/2)$\\
Six & distinct vertices 1 and 2 & $(1/2,1/2,0)$
\end{tabular}
\end{center}
In either case $H^*$ has rank one and $M\to0$.
\end{thm}
For the proof take $A=1/2$ in Theorem~\hyperref[thm10]{10}. After signing to make $a_i\ge0$, the corner $(1,1,1)$ gives $\sum y_i=0$. In sorted order the off-diagonal entries from Section~\hyperref[sec30]{30} and this row sum determine every diagonal, giving $H^*=bb^T$ since $\sum b_i=0$. Also $M\sum d_i=u\cdot\sum g_i\to0$ in these signs. The order of the two largest components in a tie does not affect this metric.

We use hatted coordinates whenever the product is uncontrolled. In particular an active extra at a cross witness forces the corresponding basis deficits to be $O(t|\zeta|)$ in these coordinates. The sign and monotonicity tests of Sections~\hyperref[sec28]{28} and \hyperref[sec31]{31}, and the duplicate test of Section~\hyperref[sec32]{32}, are already in this normalization. For a diamond, the active apex has the sign of the product by Section~\hyperref[sec32]{32}. Its positive end product may diverge.

\paragraph{Same vertex.}
For a hexagon the two tests of Section~\hyperref[sec21]{21} still give $r_2,r_3\to0$, hence $a_1=0$. For a quadrilateral both signs of 2 give equality edges, so one of the two rim components vanishes. Suppose $a_1=a_3=1/2$ after signing. The loss test of Section~\hyperref[sec34]{34} is uniform because it uses the two corners and the hatted negative witness. The star and switch arguments of Section~\hyperref[sec15]{15} still apply. For the ordering test, use $\widehat n_3$ as parameter. The first hatted coordinate is the minimum of affine bounds of slopes $O(t)$ in $\zeta$ (the second coordinate is fixed by its signed score). Thus $\Delta\zeta=(\delta+O(t))\Delta\widehat n_3$ with $\delta=d_3\to1/2$. The positive apex score increases strictly and $z/(1+h_2z)=\zeta/(1+(h_2-1)\zeta)$ increases to an end value tending to one. This supplies both comparisons used in Section~\hyperref[sec15]{15}, excluding that ordering of the components.

\newpage
\section{Incident carriers with large end products}\label{sec37}
All opposite carriers are excluded by Section~\hyperref[sec31]{31}. For the incident carrier take the 16 quadrilateral orientations of Section~\hyperref[sec34]{34} and the eight hexagon entries of Section~\hyperref[sec31]{31}. The monotonicity and zero tests exclude respectively eight and four quadrilateral orientations and four hexagons. In the other entries both ends contain 5 and the middle has the two signed basis labels and 4. Use $s=1$ for the quadrilateral after choosing $a_1+a_2=a_3$, and $s=-1$ for the positive hexagon signing.

\paragraph{When $a_3>0$.}
Use Section~\hyperref[sec32]{32} with signed product parameter chosen positive at the middle $m$, with ends $-l,r$. The representation there still has $\tau=O(t)$ because the hatted third weights are $O(t)$ by the two active ends. Write $q=1-\alpha-\beta$ and $F$ as there. Both coefficients have positive limits. The end equations give
\[
 q=O(t\min(1,l,r)),\qquad 0\le m<r,\qquad
 pF(r)\le q(1-p),\qquad -F(m)\le q(1-p),\quad p=m/r .
\]
Indeed $F$ on each side is $-q+(-q+O(t))|z|$, and $F(m)<0$. Let $X(z)$ be the image on the two basis score equalities in this parameter on the middle side. This is affine, and $X(0)$ is the image of the zero-product normal. Interpolating the two cube corners gives
\[
 \norm{X(0)}\le1-c\min(1,l,r)
\]
for a fixed $c>0$: the two absolute corner products sum to $2\delta$, and each is $(1+O(t))$ times the corresponding hatted end magnitude by substitution. At $r$ restoring the basis scores at fixed product costs $O(F(r))$ in norm, since $\delta$ stays positive. Therefore
\[
 1-q(1-p)<\norm{X(m)}
 \le(1-p)\norm{X(0)}+p(1+O(F(r))).
\]
This contradicts the bound on $q$ even if $r$ or $m$ diverges.

\paragraph{When $a_3=0$.}
Only the hexagon needs attention. Here $|d_1-d_2|<\delta$, all three products are $O(\delta)$ by hatted substitution, and the opposite third weights in the representation of 5 are $O(t\delta)$, so $\tau=O(t)$. Use Section~\hyperref[sec32]{32} through the scalar estimates, with $\theta=(m+l)/(r+l)$, $K=(1-\theta)l$. In particular the averaged deficits are $O(tK)$ and $B(n_m)>1-O(tK)$.

\newpage
The first two differences of the averaged normal from the middle are $2K(1,-1)+O(tK)$. The third difference is $O((\delta+t)K/\delta)$ by equal products. Change $\theta$ to match the middle height exactly. The end heights differ by at least two, so this costs $O((\delta+t)K/\delta)$ in weight. The new weight lies in $(0,1)$ because $K/\theta\le r+l=O(\delta)$ and $K/(1-\theta)=l=O(\delta)$. Since the first two end coordinates differ by $O(\delta)$, the change there is $o(K)$. Now $G^T n_m\to y_1-y_2$ of norm one. The supporting product gains $(2+o(1))K$, contradicting the norm bound at the new convex average.

\section{The quadrilateral pair at the boundary}\label{sec38}
Order the groups as in Section~\hyperref[sec34]{34} so $a_1=a_3=1/2$ and $a_2=0$. The same duplicate and zero tests leave classes D, A and B. In the fixed product notation of Section~\hyperref[sec34]{34}, $v_1\to e$, $v_2\to0$, $w\to-e$, and $X_h(z)\to e$ on bounded positive intervals. All positive end products tend to infinity by hatted substitution. At an active extra the projected loss is $O(t|\zeta|)$, since all opposite rim signs have hatted deficit bounded below. Hence $q_h,p_h'=O(t)$ wherever the respective extra occurs.

\paragraph{Missing orientation.}
For either missing extra use its available orientation, in which both ends contain it and the middle has both basis labels and the other extra. In the notation of Section~\hyperref[sec34]{34}, suppose $\rho/t\to+\infty$. The proof at $a_3>0$ in Section~\hyperref[sec37]{37} applies with restoration cost $O(F(r)/\rho)$, since the smaller coefficient is now $\rho$. Its contribution is $O(q(1-p)/\rho)=o(\min(1,l,r)(1-p))$, still a contradiction. Thus both losses of both extras are $O(t)$.

\paragraph{First loss estimates.}
Retain $J,C,\beta,P,Q,H$ of Section~\hyperref[sec34]{34} and take $s$ as in Section~\hyperref[sec18]{18}. The zero-product comparison is unchanged. In D and A it gives $q_s=O(t^2\min(1,m)(P+Q))$ since $p_s'=O(t\min(1,m))$. Thus $H=O(t^2(P+Q))$ from the middle. In B use the negative incidence and the positive basis end as in Section~\hyperref[sec34]{34}, dividing by its product. Whenever 4 is active at positive product, $H\ge0$ and $q_h=O(H)$ by the signed score equation and $U_2=O(tz)$, including large $z$. Therefore D and B give $Q=O(t^2P)$.

\newpage
\paragraph{Class A.}
Put $b_0=sb$. We prove $b_0\le O(tP)$. Otherwise take $b_0/(tP)\to+\infty$. In the zero-product comparison for $s$, increasing the signed second coordinate now helps 4. Thus the $Q$ term drops out:
\[
 \ell_s=O(Pp_s')=O(tP),\qquad q_s=O(t\ell_s).
\]
Let $r$ be the positive top product and $p=m/r$. With $F(z)=Hz-q_s(1+h_2z)$, $F(m)<0$, $F(r)=aU_1+b_0U_2>0$. Hence $0<p<1$ and $pF(r),-F(m)\le q_s(1-p)$. Write
\[
 X_0=X_s(0),\quad Y=G^T n_r,\quad D_0=\norm{Y-X_0},\qquad
 X_s(m)=(1-p)X_0+pY+p(U_1v_1+sU_2v_2).
\]
The squared norm before the final correction is at most
$1-c(1-p)\ell_s-p(1-p)D_0^2$ by the zero test. The product of the uncorrected vector with $v_2$ is $O(P+pD_0\sqrt\beta)$. Expanding the correction and using $B(n_m)>1-q_s(1-p)$, then dividing by $1-p$, gives
\[
 c\ell_s+pD_0^2
 \le O\left(q_s+\frac{q_s}{b_0}(P+pD_0\sqrt\beta)
              +q_s^2(1+\beta/b_0^2)\right).
\]
Absorb the mixed term by half of $pD_0^2$ and $O(q_s^2\beta/b_0^2)$. The latter is $o(\ell_s)$ since $\ell_s=O(tP)$, $\beta\le P$ and $tP/b_0\to0$. Every other term is $o(\ell_s)$ as well, a contradiction. Since $q_{-s}=q_s+2b_0$, we have $Q=O(tP)$ in all classes.

\paragraph{Returning to bounded products.}
At a positive top of product $r_h$ the active equation now gives $U_1=O(t^2P r_h)$, $U_2=O(t r_h)$. For $0\le z\le1$ interpolate the actual top image with $X_h(0)$ using weight $z/r_h$. The result has norm at most one and differs from $X_h(z)$ by $O(t^2P)v_1+O(t)v_2$. Since $X_h(z)\cdot v_2=O(P)$, the squared norm upper error is $O(tP)$. Section~\hyperref[sec19]{19}'s lower test on this bounded interval gives the matching lower estimate. The final difference and midpoint argument of Section~\hyperref[sec34]{34} now applies, excluding all quadrilateral pairs.
\newpage
\section{Finite heights for the hexagonal pair}\label{sec39}
The hatted duplicate test again leaves 48 entries. Suppose $\delta=d_3\to a_3>0$. By the mixed equality edge exchange groups so $a_1=a_2+a_3=1/2$. In Section~\hyperref[sec25]{25} notation $x\to e$, $v,w\to0$ and $B_+\to a_3$, $B_-\to1-a_3$. The mixed bottom has product $-l$, $l\sim L=d_2+\delta-d_1\to0$. The shared bottom is impossible as in Section~\hyperref[sec32]{32}. Thus use the witnesses of Section~\hyperref[sec25]{25}. The opposite bottom has bounded positive product $Z$, since its hatted product tends to $1-2a_3<1$. The opposite top diverges in product, and the mixed top may do so as well.

\paragraph{Uniform first-score estimates.}
As in Section~\hyperref[sec33]{33}, $q=o(L)$ and $q_{-5}=o(\min(m,1))$ by comparing the hatted bottom and middle with $N_3$ (for a middle away from zero use convergence of the extra). Hence $L=o(\min(m,1))$ by Section~\hyperref[sec23]{23}. In the separate case the product ordering against the opposite bottom still holds in hatted coordinates. The bounds $b,J\ge-O(q)$ of Section~\hyperref[sec26]{26} follow unchanged: on the positive side $U_2=O(tz)$, so $2+2h_2z-U_2$ stays positive, and the opposite bottom is bounded. In the shared case the same $U_2$ bound at the mixed top gives $J\ge-O(t|b|)$ when $b<0$. Using $Jm<q$ we obtain at either top
\[
 0\le U_1\le O(q(1+z+z/m)),\qquad U_2=O(tz).
\]

\paragraph{An upper test at finite height.}
For a bounded target height $k$ let $E=X_s(k)/\norm{X_s(k)}$. Then $E\cdot v=O(P)$ uniformly, since $X_s(k)\to e$. At an actual positive top of height $k_t=1+h_3 z$ the exact coordinate equations give
\[
 X_s(k_t)-G^T n_t=U_1x+O(U_1+U_2)v .
\]
Consequently
\[
 E\cdot X_s(k_t)\le1+O((1+k_t)(q+q/m+tP)).
\]
This bound is linear in height. Interpolate the scalar products with the line value at the actual bottom height $k_b$. The top weight $\theta=(k-k_b)/(k_t-k_b)$ cancels the height factor at bounded targets. No estimate on the squared norm at the diverging top is needed.

\newpage
\paragraph{Mixed line.}
At the bottom $\norm{X_-(k_b)}\le1-cL$ as in Section~\hyperref[sec33]{33}. At height zero the same outward second-coordinate test gives $\norm{X_-(0)}\ge1-O(q)-o(P)$: the product $z_-(0)$ has a finite positive limit and an $o(1)$ displacement suffices. If $m\to0$, instead take first the middle target $k_m$. There $\theta(1+k_t)=O(m)$ by $L=o(m)$ and the affine product equation. The lower bound $1-O(q)$ from the missing 4 and the upper test imply $L=O(q)+O(tPm)$ after absorption. If $m$ stays away from zero, use the zero target with $1-\theta$ bounded below, obtaining $L=O(q)+o(P)$. Thus
\[
 q+q/m=o(P).
\]
At target height $1/2$ the upper test now yields $\norm{X_-(1/2)}\le1+o(P)$. Interpolate the squared norms between $k_b\to-1$ and $1/2$ at zero, using the lower test there. It follows that $\norm{W_-}^2=o(P)$ and $f_-(k)=1+o(P)$ on every bounded interval.

\paragraph{Opposite line.}
At its bottom height $k_o=-1-h_3 Z$ both basis labels are active, so $f_+(k_o)\le1$. To get the lower bound, keep the first and signed apex scores one and increase the second by $o(1)$ until 5 reaches one. Its starting score tends to one and its derivative tends to one. The score determinant tends to $2a_3>0$ and the product stays positive by its numerator. The plane estimate and four-label obstruction give $f_+(k_o)=1+o(P)$. The upper test at height zero yields $f_+(0)\le1+o(P)$.

Divide $f_+-f_-$ by $u_+-u_-$ as in Section~\hyperref[sec33]{33}. The denominator is bounded below at both heights. The resulting affine function
\[
 2x\cdot v+(u_++u_-)\beta+2k\,v\cdot w
\]
is $o(P)$ at $k_o$ and at most $o(P)$ at zero. Its slope is therefore at most $o(P)$, because $k_o\le-1$. But the slope is $(c_++c_-)\beta+2v\cdot W_-$, with $c_s=h_2\delta/B_s$ bounded below. Thus $\beta=o(P)$, then $\norm w^2=o(P)$, $x\cdot v=o(P)$ by the bottom value, and $x\cdot w=o(P)$ by the mixed slope. This contradicts the definition of $P$, proving Theorem~\hyperref[thm13]{13}. \hfill$\square$

\newpage
\section{What remains at the boundary}\label{sec40}
Theorems~\hyperref[thm12]{12} and \hyperref[thm13]{13} reduce a possible failure of the radius bound to a single sorted axis limit. In signed carrier order, let $j$ be the vanishing axis and $i,k$ the other two. In every remaining case
\[
 d_j\to0,\qquad d_i,d_k\to1/2,\qquad
 g_j\to0,\quad g_i+g_k\to0,\quad \norm{g_i-g_k}\to1 .
\]
At a finite stage with positive axis signs, testing the two corners with $n_i=n_k=1$ gives
\[
 \norm{g_i+g_k\pm g_j}
 \le 1-(1-t)(d_i+d_k\pm d_j).
\]
The bound uses the rim representation for doubled labels and the coordinate basis for the others. Hence if $E=1-(1-t)(d_i+d_k)$, then
\[
 (1-t)d_j\le E,\qquad
 \norm{g_i+g_k}^2+\norm{g_j}^2\le E^2+(1-t)^2d_j^2,
 \qquad M(d_i+d_k)\le E .
\]
For the last inequality use
\[
 M(d_i+d_k)=u\cdot(g_i+g_k)\le
 \tfrac12\big(\norm{g_i+g_k+g_j}+\norm{g_i+g_k-g_j}\big)\le E .
\] These inequalities allow $E/t$ to be large. They do not prove an inverse-linear radius bound at this limit.

\paragraph{Reproduction.}
The script \texttt{stage23.py} joins the earlier sign and witness checks, labeling the cases passed to Section~\hyperref[sec41]{41} by the index of the vanishing component. Its table \texttt{cases23.csv} uses one-based rows of \texttt{axis20.csv}. The quadrilateral signs are counted separately. The 156 same-vertex quadrilateral orientations and 144 same-vertex hexagon entries are retained only with first component tending to zero. The 48 distinct hexagon entries are retained only with third component tending to zero. The counts describe necessary conditions, not realizability. Rational tests check the affine gap, corrected squared norm, finite-height weight and height adjustment. The asymptotic arguments remain separate from these checks.

\newpage
\section{A fixed product interval excludes the repeated vertex}\label{sec41}
\begin{thm}\label{thm14}
For the unrestricted center cost of Section~\hyperref[sec1]{1},
\[
 0<\liminf_{t\downarrow0}tF(t)
 \le\limsup_{t\downarrow0}tF(t)\le2 .
\]
In particular the exponent in the power law of \cite[Section 12]{P5} equals one.
\end{thm}
For the lower bound suppose $tR\to0$ on a sequence, and reduce as in Section~\hyperref[sec2]{2}. By Theorems~\hyperref[thm12]{12} and \hyperref[thm13]{13} we need only the cases in the table of Section~\hyperref[sec36]{36}. We first handle both rim sizes in its same-vertex row. Use positive limiting axis signs, $d_1\to0$, $d_2,d_3\to1/2$ and $p_4,p_5\to e_1$.

For $1/4\le z\le1/2$ impose $n_2=1+h_2z$, $d\cdot n=z$ and $n_1=s(1+h_1z)$ for $s=\pm1$. Then $n_3=z-1+o(1)$ uniformly, so both third scores stay strictly below one. The image is
\[
 X_s(z)=X(z)+s(1+h_1z)V,\quad X(z)=U+zW,
\]
where $V=g_1-d_1g_3/d_3$, $U=g_2-d_2g_3/d_3$, $W=h_2U+g_3/d_3$. Put $\beta=\norm V^2>0$ by invertibility and $P=\beta+|U\cdot V|+|W\cdot V|$.

\paragraph{A quantitative test at six normals.}
Use only $z\in\{1/4,3/8,1/2\}$ and $s=\pm1$. Write
\[
 f_s(z)=\norm{X_s(z)}^2,\qquad
 \epsilon=\max_{s,z}|f_s(z)-1|,\qquad A=U\cdot V,\quad C=W\cdot V.
\]
We claim $P\le134\epsilon$ whenever $h_1\ge1$. Indeed,
\[
 f_+(z)-f_-(z)=4(1+h_1z)(A+zC).
\]
Thus $|A+zC|\le\epsilon/2$ at both endpoints, giving $|C|\le4\epsilon$ and $|A|\le3\epsilon/2$. For each sign the exact midpoint identity reads
\[
 \tfrac1{16}\norm{W+s h_1 V}^2
 =2 f_s(1/4)+2 f_s(1/2)-4 f_s(3/8)\le8\epsilon .
\]
Averaging over the two signs gives $\norm W^2+h_1^2\beta\le128\epsilon$, proving the claim.

\newpage
\paragraph{Comparison with the actual scores.}
At the six normals let $\rho$ be the largest absolute deviation from one of the scores with signed labels $s,4s,5s$. Since $p_4,p_5\to e_1$ and the six normals are bounded, $\rho\to0$. Hold $z,n_2$ fixed and change $s n_1$ by $r$, adjusting $n_3$ by $-s r d_1/d_3$. For $i=1,4,5$ the derivative of $S_{si}$ with respect to $r$ is
\[
 p_{i1}-(d_1/d_3)p_{i3}\longrightarrow 1.
\]
Eventually all three derivatives are at least $1/2$. For $|r|\le2\rho$ both third scores stay strictly below one, as do the opposite signs of the three moving labels. Label 2 retains score one. At $r=-2\rho$ the maximum score is therefore one and $B\le1$. At $r=2\rho$ four distinct labels have scores at least one, so $B>1$.

The image changes by $srV$. Since $h_1\le2$ eventually, $|X_s(z)\cdot V|\le2P$. For $\rho\le1$,
\[
 \left|\norm{X_s(z)+srV}^2-f_s(z)\right|
 \le 2|r|\,|X_s(z)\cdot V|+r^2\beta\le12\rho P.
\]
The two comparisons bound $\epsilon$ by $12\rho P$. Combining them with the six-normal estimate yields
\[
 0<P\le134\epsilon\le1608\rho P,
\]
impossible since $\rho\to0$. This excludes both repeated-vertex cases without a lower bound on the transverse norm. The numerical factor controls a local score discrepancy only. It supplies no explicit lower bound on $tF(t)$.

\paragraph{Checks.}
The last part of \texttt{audit28.py} evaluates the six norms, the two difference identities and the displacement bounds on 324 rational inputs, including small transverse vectors. These checks concern the algebra. The eventual derivative bounds and the strict score separation follow from the limits above.

\newpage
\section{A rescaled height for the last hexagons}\label{sec42}
We have $d_1,d_2\to1/2$, $\delta=d_3\to0$, $|d_1-d_2|<\delta$ and $g_1\to e/2$, $g_2\to-e/2$, $g_3\to0$ for a unit $e$. Write $x,v,w,B_s$ as in Section~\hyperref[sec25]{25}. Put
\[
 b=B_+=1-h_1d_1-h_2d_2,\qquad B_-\to1 .
\]
The letter $b$ in this section denotes only the scale, not a coefficient of 4.

\paragraph{Mixed ends.}
The hatted displacement proof of Section~\hyperref[sec35]{35} through the signed order test uses only bounded $D$, $\delta\to0$ and the incidences of the 48 entries. It gives basis deficits $O(t\delta)$ in hatted coordinates at all ends, with both mixed extras and at least one opposite extra within $O(t\delta)$ of one. We do not rescale these errors back to original scores at opposite ends yet. The mixed products remain $O(\delta)$ in both normalizations. Thus the short-end argument there applies, and we exchange groups so that $L=d_2+\delta-d_1=O(t\delta)$. The bottom sharing both extras fails the zero test. We have the Section~\hyperref[sec25]{25} witnesses and full isolation of the second group.

\paragraph{The scale is positive.}
At either opposite end put $k=n_3=\pm(1+h_3z)$, $U_i=1-S_i$ for $i=1,2$. Both products $z$ are positive and tend to infinity since the hatted products tend to one. The equation
\[
 (b\mp h_3\delta)z=d_1+d_2\pm\delta-d_1U_1-d_2U_2
\]
and $U_i=O(t\delta(1+z))$ at the top give $b\ge(h_3-O(t))\delta>0$. Define
\[
 \lambda=\delta/b,\quad K=bk,\quad V=v/b,\quad W=w/b .
\]
Thus $\lambda$ is bounded. At the bottom $U_1=U_2=0$, so its height $K_o$ is negative with magnitude bounded above and below by positive constants. At the top $K_t$ is bounded below by a positive constant, since $(b+O(t\delta))z$ is bounded below. We allow $K_t\to\infty$.

\newpage
\paragraph{Lines in the new coordinates.}
Define
\[
 Z_s(K)=\frac{d_1+s d_2+\lambda K}{B_s},\quad
 u_s(K)=sb(1+h_2 Z_s(K)),\quad
 Y_s(K)=x+u_s(K)V+KW .
\]
The slope is $T_s=W+s c_s V$, with $c_s=h_2\delta/B_s$. In particular $c_+\asymp\lambda$, $c_-=O(b\lambda)$. To keep notation separate, $u_s$ is a scalar function here. At an actual opposite end the exact image is
\[
 (1-U_1)x+
 [u_+(K)-h_2(d_1U_1+d_2U_2)-bU_2]V+KW .
\]
In the bottom equation the coefficients are unperturbed. Divide the top equation by $K_t$. The coefficient of $V$ then differs from $u_+(K_t)/K_t$ by $O(t\lambda)$, and the right side after transferring the $x$ term is bounded. The two rows in $V,W$ have determinant
\[
 u_+(0)(1-K_o/K_t)+O(t\lambda),
\]
bounded away from zero since $u_+(0)\to1$. Their coefficients are bounded, proving $V,W=O(1)$.

Put
\[
 \beta=\norm V^2,\qquad P=\beta+\norm W^2+|x\cdot V|+|x\cdot W|.
\]
Here $P>0$ and $P=O(1)$. Changing the two bounded scalar coefficients of $V,W$ by $O(Y)$ changes the squared norm by $O(PY)$ for bounded $Y$. For bounded original heights, changes of the original plane coordinates have an extra factor $b$ because $v=bV,w=bW$.

\paragraph{The first deficit at the tops.}
Use $q,J,m$ of Section~\hyperref[sec26]{26} and denote its coefficient $b$ by $b_0$. As there, $q=O(tL)$, $L=O(tm)$, and $Jm<q$. The ordering of an opposite witness with 4 above the opposite bottom follows in hatted height from Section~\hyperref[sec35]{35}. The separate case of Section~\hyperref[sec26]{26} gives $b_0,J\ge-O(q)$ as $U_2=O(t\delta(1+z))$ at opposite cross witnesses for the fully isolated group. In the shared case $J\ge-O(t|b_0|)$ for $b_0<0$ by the mixed top. At the opposite bottom $Z$ the inequality
\[
 -q+JZ-2b_0(1+h_2Z)<0
\]
gives $|b_0|=O(q/(1+Z))$ in the shared case with $b_0<0$, by absorbing $O(t|b_0|Z)$. For $b_0\ge0$ we need only $J\ge0$, which follows in that case from the shared top equation or the separate positive witness. Thus the negative part of $b_0$ is $O(q)$ in both cases. On either top
\[
 U_1=O(q(1+z+z/m)).
\]

\newpage
\section{Comparing slopes at the rescaled heights}\label{sec43}
\paragraph{Mixed line.}
We give the order bookkeeping needed when $b$ is small. For $f(k)=\norm{Y_-(bk)}^2$ the actual mixed bottom and top heights $k_b,k_t$ tend to $-1,1$. As in Section~\hyperref[sec35]{35},
\[
 f(k_b)\le1-cL,\quad
 f(k_t)\le1+O(bPt\delta+q+q\delta/m),\quad
 f(0)\ge1-O(q+bPt\delta)
\]
for a fixed $c>0$. Indeed $x\to e$, $v\to0$, the mixed denominator tends to one and the second-coordinate cost on the plane is $O(bP)$ per unit on bounded intervals. At zero height the product is asymptotic to $\delta$ and increasing the signed second coordinate by $O(t\delta)$ raises both second-group scores to at least one as in Section~\hyperref[sec35]{35}. For $m<\delta/2$ use also $f(k_m)>1-O(q)$ and top weight $O(m/\delta)$ bounded away from one. Otherwise use height zero. The interpolation in Section~\hyperref[sec27]{27} now gives
\[
 L=O(bPtm),\quad q=O(bPt^2m),\quad
 f(k_b),f(k_t)=1+O(bPt\delta),\quad
 b^2\norm{T_-}^2=O(bPt\delta).
\]
Since $f$ is quadratic with coefficients of $f-1$ bounded by $O(bPt\delta)$, on bounded rescaled intervals we have
\[
 \norm{T_-}^2=O(Pt\lambda),\qquad \norm{Y_-(K)}^2=1+O(Pt\lambda).
\]

\paragraph{The opposite bottom.}
We claim $\norm{Y_+(K_o)}^2=1+O(Pt\lambda)$. The upper bound is immediate. At the actual bottom $S_5=1-O(t\lambda)$ by full isolation and $1+z=O(1/b)$. Hold $S_1,S_{-3}$ fixed and increase $S_2$ by $y$. Write $n_o$ for the starting normal. The displacement is
\[
 \Delta n=y e_2+
 \frac{d_2y}{d_1+d_2-\delta}(n_o-e_1-e_2+e_3).
\]
This follows by solving for the change of product. Apply the linear functional $S_5-S_2$ on the positive side: its coefficients are $o(1)$ and its value at $n_o$ is $O(t\lambda)$. Thus $S_5$ increases with derivative $1+o(1)$ despite the large normal. A change $y=O(t\lambda)$ reaches four scores at least one and alters $(bn_2,bn_3)$ by $O(t\lambda)$ on the plane. This proves the claim.

\newpage
\paragraph{A one-sided comparison suffices.}
At the opposite top $U_1=O(Pt^2 K_t)$ by the new bound on $q$, and $U_2=O(t\lambda K_t)$. Let $E_0$ be the unit direction of $Y_+(0)$ if its norm exceeds one. Then $|E_0\cdot V|=O(P)$ since $u_+(0)$ is bounded. The actual top equation gives
\[
 E_0\cdot Y_+(K_t)\le1+O(P(t\lambda+t^2)K_t).
\]
Interpolate with the bottom using top weight $-K_o/(K_t-K_o)$. This proves $\norm{Y_+(0)}^2\le1+O(P(t\lambda+t^2))$, also true if its norm was at most one.

At $K_o$ and zero, $u_+-u_-=2u_+(1-h_1d_1)/B_-$ is bounded below by a positive constant since $u_+(K_o)=b(1+h_2 z_o)\asymp1$. Divide the squared norm difference by this quantity. The affine quotient
\[
 Q(K)=2x\cdot V+(u_++u_-)\beta+2K V\cdot W
\]
has $Q(K_o)=O(Pt\lambda)$ and $Q(0)\le O(P(t\lambda+t^2))$. Hence
\[
 (c_++c_-)\beta+2V\cdot T_-\le O(P(t\lambda+t^2)).
\]
To absorb the scale, $\norm W^2=O(Pt\lambda+c_-^2\beta)$, and the bottom value of $Q$ gives $|x\cdot V|\le O(\beta)+o(P)$. The mixed polynomial gives $Y_-(0)\cdot T_-=O(Pt\lambda)$ and therefore $|x\cdot W|\le O(\beta)+o(P)$. It follows that $P=O(\beta)$. Using Cauchy--Schwarz in the slope inequality now yields
\[
 \lambda\le O(t\lambda+t^2+\sqrt{t\lambda}),\qquad
 \lambda=O(t),\qquad \norm W=O(t\norm V).
\]
In particular $b-h_3\delta\sim b$ and the actual top equation gives $K_t=O(1)$ by nonnegativity of the deficits. The estimate $\delta=O(tb)$ is stronger than a bound by $O(t)$ alone.

\newpage
\section{The last projection and the unrestricted lower bound}\label{sec44}
Let $p$ be the norm of the component of $V$ perpendicular to $x$. We show $\norm W=O(tp)$. Only $p=o(\norm V)$ along a subsequence needs consideration. Then $\norm V$ stays bounded below, since $x\to e$, $|x\cdot V|=O(\beta)$ and $\beta=\norm V^2$. At both opposite ends the original score deficits are $O(t\lambda)$ since $K$ is bounded and the hatted deficits are $O(t\delta)$. Their norms are $1-O(t\lambda)$ by the fourth high label. The top and bottom image equations consequently give
\[
 \norm{Y_+(K_o)}^2,\ \norm{Y_+(K_t)}^2=1+O(t\lambda).
\]
Both slopes have squared norm $O(t\lambda)$ by the mixed estimate and $\lambda=O(t)$. Subtract the quadratic terms to obtain $\norm{Y_s(0)}^2=1+O(t\lambda)$ and $Y_s(0)\cdot T_s=O(t\lambda)$ for each sign.

The two zero-height vectors have perpendicular components $O(p)$ relative to $x$. Hence $Y_+(0)=\mu Y_-(0)+O(p)$ with bounded $\mu$ by matching parallel components. Also $|Y_+(0)\cdot V|$ stays positive and bounded away from zero. Subtracting the slope products gives
\[
 (c_++c_-)|Y_+(0)\cdot V|
 \le O(t\lambda+p\sqrt{t\lambda}).
\]
Thus $\lambda=O(tp^2)$, and $\norm W=O(\sqrt{t\lambda}+\lambda)=O(tp)$.

Return to the original plane. The perpendicular component of $v$ has length $bp>0$, and $\norm w=b\norm W=O(tbp)$. Projecting onto the span of $x,v$ as in Section~\hyperref[sec27]{27} gives
\[
 \norm{\Pi u}=O(M/(bp))\le O(tR)=o(1)
\]
since $w\cdot c_3=M$. As $w\cdot u=M\delta/(1-h_1d_1)$, the perpendicular line of $c_3$ gives
\[
 (1-o(1))M/\norm{c_3}\le O(M\delta)+\norm w\,\norm{\Pi u}=O(Mt).
\]
Cancellation contradicts $tR\to0$. 
\paragraph{Passage to the infimum.}
If $\liminf_{t\downarrow0}tF(t)=0$, choose $t_n\downarrow0$ with $t_n F(t_n)\to0$ and configurations with $R_n<F(t_n)+1$. Then $t_nR_n\to0$ even after the perturbations of Section~\hyperref[sec2]{2}. In the extracted basis the limiting one-norm of $d$ is at most one. Theorem~\hyperref[thm12]{12} excludes a limit below one. At equality Theorem~\hyperref[thm13]{13} leaves just the repeated vertex covered by Section~\hyperref[sec41]{41} and the pair excluded above. This proves the lower bound without assuming attainment or uniform constants across subsequences.
\newpage
\section{An upper construction and the exponent}\label{sec45}
We construct a unique optimum by separating its twelve face weights from all other weights. Fix a sufficiently small $z>0$, put $w=1-z$, $H=1/z$, $a=(1+z^2/2)w$, $r=w(1-a)/2$, $E=(3a-4w)r+r/4$. Before dividing by $H$, define
\[
 A(l,b,v)=(1+t^2(l+b)/2,t^2(l-b)/2,Htv),\quad
 B(l,b,v)=(t^2(l-b)/2,1+t^2(l+b)/2,H(2+tv)).
\]
Use the five centers
\[
\begin{aligned}
 X_1&=A(-rt/4,4r+Et,1-a),\\
 X_2&=A(-wa+(4w^2a+r/4)t,-wa+(4w^2a-r/4)t,0),\\
 X_3&=B(rt/2,3rt/2,2a+1-(1-a)t/2),\quad X_4=B(0,0,2a),\\
 X_5&=(-rt/w,-1+rt/w,2H/(wt)).
\end{aligned}
\]
The axis is vertical and half-lengths are $H(1+t,1,1+t,1,h)$, $1\le h\le1+t$. In the numbering of Section~\hyperref[sec3]{3} use
\[
 S=\{1,4,8,9,12,15,17,22,31,32,36,37\}.
\]
Its alternating count is odd and among its 4095 nonempty subsets only $S$ has zero boundary, checked by symmetric difference in \texttt{upper/independent.py}.

For each face set $h=1+t$ on $S$ and $h=1$ outside, the adverse choices by hull inclusion. Multiply the six signed endpoints by $D=wtz$ and call them $P_j$, starting at zero in face order, lower endpoint before upper prior to signing. Use $T=D^2(1/2\pm rt^3/100)$ with plus on $S$. The following digits give the selected indices, in absolute-triple order.
\begin{center}
\begin{tabular}{c|cccc}
labels & $+++$ & $++-$ & $+-+$ & $+--$\\\hline
123&24&34&02&02\\
124&24&34&02&02\\
125&04&14&02&02\\
134&02&24&24&12\\
135&024&024&034&124\\
145&024&024&034&124\\
234&02&02&24&14\\
235&02&02&024&124\\
245&024&024&12&12\\
345&0&04&02&02
\end{tabular}
\end{center}
\newpage
For a selection let $G$ be its Gram matrix and put $c=\operatorname{adj}(G)\mathbf1$, $U=\sum c_i$, $Z=\sum c_iP_i$ over that selection. The exact tests are $c_i>0$ together with
\[
\begin{cases}
 2U Z\cdot P_j-\norm Z^2-TU^2>0\quad(0\le j<6), &\text{on }S,\\
 TU^2-\norm Z^2>0,&\text{outside }S .
\end{cases}
\]
On $S$ the inequality holds on the entire hull by affinity. Completing the square at $Z/U$ gives the strict lower bound on squared distance. Outside $S$, $Z/U$ is a convex combination giving the strict upper bound. Any competing detecting family must include a face outside $S$, since no nonempty proper subset of $S$ is a cycle. Undoing the endpoint scaling and then dividing the configuration by $H$, the winning squared weights exceed $(1/2+rt^3/100)/H^2$ and every competitor has a squared weight below $(1/2-rt^3/100)/H^2$. Here $r>0$ for small positive $z$. The normalized minimum and maximum half-lengths are exactly $1$ and $1+t$.

The scaled coordinates are polynomials in $t,z$. The script \texttt{upper/limit.py} expands all 191 tests over the rationals. For each it records the lexicographically least exponent pair with $t$ first, and its strictly positive coefficient, in \texttt{upper/leading.csv}. The coefficient of the lowest power of $t$ is therefore positive for every sufficiently small fixed $z>0$. There are finitely many tests, giving a common range of $z$ and then a common range of $t$ depending on $z$.

After division by $H$ the first four centers stay bounded for fixed $z$ and the fifth norm times $t$ tends to $2/w$. Thus $\limsup_{t\downarrow0}tF(t)\le2/(1-z)$ for every sufficiently small fixed $z>0$. Letting $z\downarrow0$ gives the upper bound without interchanging limits. Together with Section~\hyperref[sec44]{44} this proves Theorem~\hyperref[thm14]{14}. In the notation $F(t)\sim Ct^{-\alpha}$ of \cite[Section 12]{P5}, it follows that $\alpha=1$ and $0<C\le2$. \hfill$\square$

\paragraph{Verification and limits.}
The table \texttt{cases24.csv} passes the 300 same-vertex rows to the fixed product argument and tests both label orders of the 48 hexagon rows. A zero test in one order excludes that order when the bottom is short. The other entries use the rescaled argument. The script \texttt{stage24.py} also checks exact identities for rational data, including scales close to zero. The directory \texttt{upper} preserves the earlier construction and its own checks. The code verifies finite assertions and algebraic examples. The limiting estimates require the arguments in the paper. No numerical lower constant or sharp value of $C$ is obtained.

\newpage
\section{Checks on the singular limit}\label{sec46}
We spell out the dependencies used in Sections~\hyperref[sec42]{42}--\hyperref[sec44]{44}. All estimates here refer to a fixed extracted sequence. No positive lower bound for $b$, $P$, $\lambda$ or $p$ is imposed.

\paragraph{Before the bound on the top height.}
Write $S=d_1+d_2$. At the opposite top the original deficits satisfy $0\le U_i\le C t\delta(1+z)$. Hence
\[
 (b-h_3\delta+Ct\delta)z\ \ge\ S+\delta-Ct\delta
\]
after increasing the constant. This proves the sign of $b$ without dividing by $b-h_3\delta$. At the bottom
\[
 K_o=-b-h_3(S-\delta)/(1+h_3\lambda),
\]
so $-K_o$ is bounded above and below once $\lambda=O(1)$. At the top we use only $K_t\ge c>0$, $U_i/K_t=O(t\lambda)$ and
\[
 u_+(K_t)/K_t=u_+(0)/K_t+c_+ .
\]
Thus the determinant in Section~\hyperref[sec42]{42} has main term at least $u_+(0)\to1$, even for $K_t\to\infty$.

\paragraph{Where the mixed scale enters.}
At original height $k$ the cost in squared norm of a bounded change $Y$ of the second plane coordinate is $O(bPY)$ in absolute value, using $Y\ge0$ for its magnitude. Indeed $|Y_-(bk)\cdot V|\le O(P)$ and the correction vector is $\pm bYV$. The factor $b$ must be retained before extracting the curvature. More explicitly, if $f(k)-1=A_0+A_1k+A_2k^2$ in Section~\hyperref[sec43]{43}, the bounds at $k_b,0,k_t$ give
\[
 |A_i|=O(bPt\delta)\quad(0\le i\le2)
\]
because the three interpolation nodes tend to $-1,0,1$. At $K=bk$ the coefficient bounds in increasing degree become $O(b^2Pt\lambda)$, $O(bPt\lambda)$ and $O(Pt\lambda)$. In particular one can compare at $K_o$ although its original height is unbounded.

\paragraph{Projection at the opposite top.}
The scalar test uses the direction at $K=0$ only if its norm exceeds one. The error contribution is bounded by a constant times
\[
 P(t^2+t\lambda)\frac{(-K_o)K_t}{K_t-K_o}
 \le P(t^2+t\lambda)|K_o| .
\]
Squaring an error growing with the top height before this interpolation would lose uniformity.

\newpage
\paragraph{Absorption and the final angle.}
Put $\epsilon=t\lambda+t^2$. The two bounded-height comparisons give
\[
 \norm W^2\le O(Pt\lambda+c_-^2\beta),\quad
 |x\cdot V|\le O(\beta+\sqrt{\beta}\norm W+Pt\lambda).
\]
For the other scalar product use $W=T_-+c_-V$ and $x=Y_-(0)-u_-(0)V$. The contribution from $T_-$ is $O(Pt\lambda+\sqrt{\beta Pt\lambda})$. Thus $P\le O(\beta)+o(P)$ without presupposing $\beta/P$ bounded below. Dividing the slope inequality by $\beta>0$ gives $\lambda\le C(\epsilon+\sqrt{t\lambda})$. Absorb $Ct\lambda$ and use $C\sqrt{t\lambda}\le\lambda/4+C^2t$. Only after this step do we use $K_t=O(1)$.

If $p/\norm V\to0$, then $|x\cdot V|/\norm V\to1$, forcing $\norm V$ away from zero. In Section~\hyperref[sec44]{44} the residual after matching parallel components is exactly
\[
 Y_+(0)-\mu Y_-(0)=(u_+(0)-\mu u_-(0))V_\perp,
 \qquad V_\perp=V-\frac{x\cdot V}{\norm x^2}x .
\]
Hence the slope comparison loses at most $O(p\sqrt{t\lambda})$. After absorbing the term of order $t\lambda$, division by $\sqrt{\lambda}>0$ gives $\sqrt{\lambda}=O(p\sqrt t)$. Finally $bp>0$ at every finite stage because $g_1,g_2$ are independent, and $\norm w/(bp)=O(t)$ precedes the bound on $\Pi u$.

\paragraph{Separate enumeration.}
The stand-alone program \texttt{audit25.py} generates the 13 nonempty signed coordinate carriers modulo reversal and takes pair orbits under permutations, coordinate sign changes and exchange. It matches subset boundaries from two halves of each compatible list and rejects supports containing any shorter nonempty cycle. For each remaining support it uses truth tables on $2^{11}$ signs with the first face fixed. The rim, interior edge and vertex counts are imposed on all signs simultaneously. It compares the resulting multiset of signed triangles and support indices with the 608 entries of Section~\hyperref[sec28]{28}. It then checks the 882 orientations and reconstructs the final 348 entries including both group orders. This checks enumeration and routing, not the geometric exclusions. \texttt{algebra25.py} clears denominators in 15 rational identities and checks nonzero perturbations separately. Neither program verifies the limiting arguments by formal deduction.

\newpage
\section{Checks across the axis regimes}\label{sec47}
The comparisons below use the local notation of the cited sections. They identify which errors stay small when a product goes to zero or to infinity.

\paragraph{Changing normalization.}
For a signed label $i$ put $U_i=1-S_i$. Then
\[
 1-p_i\cdot\widehat n+(h_i-1)|\zeta|=\frac{U_i}{1+|z|}.
\]
Thus a hatted deficit $O(t|\zeta|)$ gives $O(t|z|)$ in the original coordinates. In Section~\hyperref[sec35]{35} the opposite products stay bounded because $2A<1$. In Section~\hyperref[sec39]{39} the top product can diverge. The factor $1+|z|$ must then be retained up to interpolation. At the incident edge of Sections~\hyperref[sec22]{22} and \hyperref[sec37]{37} with $\delta\to0$, only mixed products occur. Their $O(\delta)$ bound permits the same height correction in both proofs, since $D$ need only stay bounded.

\paragraph{Sign of the first extra.}
Use $U_1=1-S_1$, $U_2=1-S_{s2}$ for $s=\pm1$. For $z\ge0$, Section~\hyperref[sec26]{26} uses $p_4=a e_1-b e_2+\tau d$. Direct substitution gives
\[
 S_4-1=-q+Jz-(1+s)b(1+h_2z)-aU_1+s bU_2,
\quad q=1-a-b,\quad J=ah_1+bh_2+\tau-h_4 .
\]
To use the convention of Section~\hyperref[sec34]{34} set $b'=-b$, $q_s=1-a-s b'$ and $H'=J+qh_2$. The same expression becomes
\[
 H'z-q_s(1+h_2z)-aU_1-s b'U_2 .
\]
In particular the coefficient multiplying the second deficit changes with the orientation, even when the deficit itself vanishes at one end.

\paragraph{Extending the positive line across the mixed bottom.}
In Sections~\hyperref[sec27]{27}, \hyperref[sec35]{35} and \hyperref[sec39]{39} write $H=d_1h_1-d_2h_2$, $B_-=1-H$ and $z_b=z_-(k_b)$. The actual product is $-l<0$. Using $n_1=1+h_1l-U_1$ and $n_2=-1-h_2l+U_2$ gives
\[
 B_-(z_b+l)=-2Hl+d_1U_1-d_2U_2 .
\]
At this bottom $U_2=0$ and $U_1=O(tl)$. The off-plane formula of Section~\hyperref[sec25]{25} gives exactly
\[
 G^T n_b-X_-(k_b)=(2h_1l-U_1)x+[h_2(z_b-l)+U_2]v .
\]
In Sections~\hyperref[sec27]{27} and \hyperref[sec35]{35}, $H=O(\delta+t)$, hence the difference is $2l(x-v)+o(l)$. In Section~\hyperref[sec39]{39}, $H\to a_3$ and $B_-\to1-a_3>0$. Here $z_b=O(l)$ suffices because $v\to0$. In each case $X_-(k_b)$ and $x-v$ tend to the same unit vector. Thus
\[
 \norm{G^T n_b}^2-f_-(k_b)=(4+o(1))l .
\]
This proves the strict bottom loss without requiring a relative error tending to zero in $z_b+l$ in the last regime.

\newpage
\paragraph{Weights close to an endpoint.}
For the affine function $F$ in Sections~\hyperref[sec37]{37}--\hyperref[sec38]{38}, $F(0)=-q$, $F(m)<0<F(r)$ and $p=m/r\in(0,1)$ give
\[
 pF(r)+[-F(m)]=(1-p)q .
\]
Both summands are positive. In class A this bounds $pU_2$ by $(1-p)q_s/b_0$ before any division by $1-p$. In the contradiction branch $b_0/(tP)\to\infty$, the quadratic error after absorption satisfies
\[
 \frac{q_s^2\beta}{\ell_s b_0^2}
 =O\left(\frac{t^2\ell_s P}{b_0^2}\right)
 =O\left(t\left(\frac{tP}{b_0}\right)^2\right)=o(1).
\]
This uses $q_s=O(t\ell_s)$ and $\ell_s=O(tP)$ and is uniform as $p\to1$.

For Section~\hyperref[sec39]{39} let $k_b\le k\le k_t$, $k_b\le-1$, and $\theta=(k-k_b)/(k_t-k_b)$. Then
\[
 \theta(1+k_t)=(k-k_b)\left(1+\frac{1+k_b}{k_t-k_b}\right)\le k-k_b.
\]
For the mixed middle, $k_m-k_b=B_-(m-z_b)/\delta=O(m)$ since $l=o(m)$ and $\delta\to a_3>0$. This explains the extra factor $m$ in the upper test. Squaring the top error before this step would introduce an uncontrolled height factor.

\paragraph{Matching the finite cases.}
The comparison in \texttt{transfer26.py} retains the carrier class, rim size, rim signs, signed triangles and orientation. Omitting the class gives 34 ambiguous keys with 58 excess rows among the 882 oriented entries. The earlier restricted pair lookup has a unique type for each of its 116 keys. All 296 quadrilateral entries match individually. Of the $206\cdot2$ hexagon trials, 206 fail the sign test and two more fail the edge sign condition. The remaining 204 match individually. The other $882-296-204=382$ trials comprise 364 duplicate tests and 18 incident-edge tests (12 monotonicity, four interpolation and two zero-product tests). These counts refer to trials, not inequivalent geometric configurations.

\paragraph{Scope of the computations.}
The file \texttt{bounds26.py} checks 19 algebraic identities by clearing denominators and runs 768 rational tests of height alignment, finite targets and bottom signs. The tests vary small parameters independently. They do not establish geometric realizability, uniform constants or the analytic exclusions. The latter depend on the arguments above and in the respective sections.

\newpage
\section*{Reproduction and disclosures}
\pdfbookmark[1]{Reproduction and disclosures}{reproduction}
\paragraph{Files and procedure.}
From the extracted source directory run \texttt{python3 anc/replay.py}. The programs use Python 3.11 or later and SymPy (tested with 1.14.0). The driver verifies the SHA-256 hashes listed in \texttt{anc/manifest.json}, runs the checks in a temporary directory and compares the resulting tables with the supplied CSV files. Program and data paths in the text are relative to \texttt{anc/}. The script \texttt{stage24.py} compares the endpoint digits in Section~\hyperref[sec45]{45} with \texttt{upper/faces.csv}. The manuscript is the single top-level \texttt{main.tex}. Run pdfLaTeX twice for the internal links.

\paragraph{An additional check of Section~\hyperref[sec45]{45}.}
The program \texttt{upper\_v1.py} reads the face set and the endpoint choices directly from the paper and rebuilds the scaled points. For two selected points $X,Y$ the weights before normalization are $Y\cdot(Y-X)$ and $X\cdot(X-Y)$. For three points $X,Y,Z$ put $N=(Y-X)\times(Z-X)$. The first weight is $N\cdot(Y\times Z)$ and the other two follow by cycling. These are the row sums of the Gram adjugate. For a single point the weight is one. With $Z$ again denoting the weighted sum of Section~\hyperref[sec45]{45}, the identity
\[
 \norm Z^2=c^TGc=U\det G
\]
allows one factor of $U$ to be removed before computing the first nonzero term. Restoring that factor recovers the exponent pair and coefficient of each of the 191 tests. This check uses the variable $z$ of Section~\hyperref[sec45]{45}. The older fixed-parameter example in \texttt{upper/} has a separate purpose.

\paragraph{Scope and related work.}
The finite computations check the listed incidences, polynomial signs and selected algebraic identities. The passage to limiting configurations and the asymptotic bounds require the arguments in the text. This paper uses the disk method of \cite{P3} and the radius problem of \cite{P5}. The proof of the two-sided order estimate includes the needed disk and margin arguments in Section~\hyperref[sec2]{2}. The conclusion about the power-law coefficient and exponent invokes the existence result of \cite[Section 12]{P5}.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT was used extensively in developing the arguments, drafting the manuscript, writing the verification programs and checking the results. The computational checks do not constitute independent human review.

\end{document}